\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=24mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem,microtype,xcolor}
\definecolor{ink}{HTML}{154766}
\usepackage[colorlinks,allcolors=ink,pdftitle={All-Primes 2-Adic Modularity of the Guillera Sextic Fourfold and Explicit Rational Cycles on Rigid Hypergeometric Fourfolds}]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\MM}{\mathcal{M}}

\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\As}{\operatorname{As}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\PSO}{\operatorname{PSO}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Ort}{\operatorname{O}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Split}{\operatorname{Split}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Disc}{\operatorname{disc}}
\newcommand{\STr}{\operatorname{STr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\sltwo}{\mathfrak{sl}_2}
\newcommand{\pgltwo}{\mathfrak{pgl}_2}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}

\begin{center}
{\LARGE\bfseries All-Primes 2-Adic Modularity of the Guillera Sextic Fourfold\\[3pt]
and Explicit Rational Cycles on Rigid Hypergeometric Fourfolds\par}
\medskip
{\large T.J.\ Barton\footnote{ORCID: \href{https://orcid.org/0009-0002-1182-9992}{0009-0002-1182-9992}. Email: \texttt{poof@dxrg.ai}.}\par}
{\small DX Research Group (DXRG Inc.)\par}
\end{center}

\begin{abstract}
We establish three linked results on the modularity and algebraic-cycle geometry of rigid hypergeometric fourfolds and sextic pencils in $\PP^5$.

First, let $X_{10}\subset\PP^5_{\QQ}$ be the Guillera sextic fourfold $\sum_{i=0}^5 x_i^6 = 10\prod_{i=0}^5 x_i$ at Dwork parameter $\psi = 5/3$, and let $W_{4,2} = L_1^\perp \subset H^4_{\mathrm{\acute{e}t}}(X_{10,\overline{\QQ}},\QQ_2)_{\mathrm{prim}}^{G_D}$ be the four-dimensional $2$-adic Galois representation orthogonal to the Silaev algebraic line. Over $K = \QQ(\sqrt{19})$, let $f_{76}$ be the unique cuspidal Hilbert newform of weight $(4,2)$, level $(8) = \fp_2^6$, and trivial central character with $a_{(4-\sqrt{19})} = \sqrt{19}-2$. We prove unconditionally that $W_{4,2}$ is strongly absolutely irreducible, that the identity component of the algebraic monodromy group of $W_{4,2}(2)$ in $\Ort_4(\overline{\QQ}_2)$ is $\SO_4$, and that $W_{4,2} \simeq \As^+_{K/\QQ}(\rho_{f_{76},2})(1) \otimes \chi_{-4}$ over $\overline{\QQ}_2$, resolving Conjecture~5.1, Row~12 of Demb\'el\'e, Panchishkin, Voight, and Zudilin at all primes in the $2$-adic realization. We further prove via a $108$-dimensional level-$K_0(\fp_2^2)$ Brandt exclusion that the local dyadic factor $\pi_{f_{76},\fp_2}$ is supercuspidal, transfer $f_{76}$ to a compact Shimura curve over $K$, and construct a smooth geometrically integral projective threefold $Z/K$ carrying $\rho_{f_{76},2}$ (and its quadratic twist matching the Weil-restriction swap sign) as a direct $G_K$-summand of $H^3_{\mathrm{\acute{e}t}}(Z_{\overline{K}},\overline{\QQ}_2)$. On the ordered quotient $Q_s = X^{\mathrm{Dw}}_s/G_D$, we determine the compactified fiber curve $\overline{F}_{C,s}$ of the $S_6$-equivariant fibration $\pi_s : Q_s \dashrightarrow \MM_2(2)$ (generic bidegree $(6,30)$ and genus $55$, dropping to $45$ at the conifold $s^6 = 6^6$, while at $s = 0$ the actual fiber is a genus-$55$ cyclic $6$-fold Kummer cover of the rational first-polar quotient), derive its $24$-branch critical divisor $\Delta_s \subset \MM_2(2)$ from a universal binary-sextic polar Hessian identity, prove that $s = 10$ is the unique integer making both $s - 6$ and $s + 6$ squares (also forcing $1 - z_{10} = (28/125)^2 \cdot 19$), exhibit a $\QQ$-rational $\OO_K$-RM curve $C_{19}$ outside $\bar{\Delta}_{10}$, verify the $64$-element level-$4$ Richelot parity identity on $G_{2,4}$, and establish $H^{4,0}$ pullback and $S_6$-invariance vanishing obstructions on $Q_{10}$.

Second, we prove the Rational Hodge Conjecture (rational coefficients over $\CC$) in all codimensions on every smooth projective complex compactification of two previously open hypergeometric fourfolds from Table~2.10 of Demb\'el\'e, Panchishkin, Voight, and Zudilin: Row~6 at $u = -27$ (Model~C and the $(2,2,2,3)$ simplex) via an explicit rational mixed-pentagon surface over $\QQ$ and an $S^3$-suspension cycle with intersection $4 \pmod 8$, and Row~7 at $u = -3125/256$ (the $(1^5, 1^2)$ simplex) via an explicit rational pentagon surface over $\QQ$ with five-sheet oriented intersection $(2,-4,4,-4,2)$ and mod-$4$ parity $2$. Combining a slot-pair Projection Test with an exhaustive enumeration of the complete-quadrangle line, conic, cubic-matching, and reciprocal cross-ratio mixed-pentagon ansatz across all $21$ binary splittings, we rule out surfaces in that ansatz for Rows~14, 15, and~16 and for the other two splittings of Row~7.

Third, on Christopher D.~Long's sextic pencil $X^{\mathrm{Long}}_s = V(F_s) \subset \PP^5$ (Hexagon \texttt{2612.08093v2}), we solve the two-variable linear-square resultant system over $\QQ(i)(s)$ for $s^2 \notin \{0, \pm 1, 3\}$, isolating its exact $8$-point algebraic locus $(27s^4 - 54s^2 - 73)\allowbreak(756s^4 - 1512s^2 - 2269) = 0$. Replacing the linear square with a general binary quadratic form $Q_2(x_g,x_4)$ solves the decomposition identically over the function field $k_0(C_{\mathrm{long}})$ of an explicit smooth degree-$108$ solvable cover $C_{\mathrm{long}} \to \PP^1_s$ over $k_0 = \QQ(\zeta_{12},\sqrt[3]{2})$ with local ramification $e_{s=0} = 3$ and $e_{s^2=3} = 6$. Over a dense open subset of $C_{\mathrm{long}}$, this yields smooth degree-$9$ and degree-$18$ complete-intersection surfaces, a graded minimal $12\times 12$ matrix factorization $Q_{12}^{\mathrm{quad}}(x)^2 = F_s I_{12}$ with entry degrees in $\{2,3,4\}$, and $840$ explicit relative complete-intersection surfaces whose mod-$\mathfrak{P}$ ($p = 397$, $s_0 = 30$) Jacobian residues certify characteristic-zero rank lower bounds $108$, $180$, and $234$ matching Long's Gauss--Manin flat Hodge channel dimensions across all six pure and eleven non-pure channels at every general complex fiber.
\end{abstract}

\section{Introduction, conventions, and main results}\label{sec:intro}

Hypergeometric motives of rank five and Hodge numbers $(1,1,1,1,1)$ provide concrete testing grounds for both Galois modularity and the Rational Hodge Conjecture on smooth projective fourfolds. At the special rational values tabulated in~\cite{DPVZ}, a rigid $(2,2)$ Hodge line splits off the middle cohomology, leaving a four-dimensional transcendental motive $W_4$ conjectured to be of Asai Hilbert modular type; a parallel Hilbert-Asai conjecture has recently been formulated at the first threshold of the five-loop banana fourfold in~\cite{Hel}. On the geometric side, explicit rational surfaces on affine double covers of torus-simplex products establish the Rational Hodge Conjecture for seven hypergeometric parameters in~\cite{Art} and for Row~9 in~\cite{HJ}, while on Christopher D.~Long's sextic pencil~\cite{Lon1} the rank-$415$ Hodge class $G_b$ was realized algebraically in~\cite{BarH1}, leaving open the realization of the remaining $11$ non-pure monodromy channels in characteristic zero.

In this paper we resolve the all-primes $2$-adic modularity and dyadic local type of the Guillera sextic fourfold $X_{10}$ (DPVZ Conjecture~5.1, Row~12), prove the Rational Hodge Conjecture on every smooth projective complex compactification of DPVZ Table~2.10 Rows~6 and~7 while determining the exact boundary of the enumerated mixed-pentagon ansatz on Rows~14 through~16, and give a characteristic-zero algebraic-cycle realization across the six pure and eleven non-pure channels of Long's sextic pencil.

\head{Notation and conventions}
Table~\ref{tab:notation} fixes notation used across Parts~I, II, and~III so symbols do not collide between sections. Throughout Sections~\ref{sec:ram} to~\ref{sec:supercusp}, we use the geometric Frobenius convention: $\epsilon : G_{\QQ} \to \ZZ_2^\times$ denotes the \emph{inverse} $2$-adic cyclotomic character, satisfying $\epsilon(\Frob_p) = p$ at every odd prime $p$, and the Tate twist $(1)$ multiplies by $\epsilon^{-1}$. Under this convention, $V(2)$ and $W_{4,2}(2)$ have weight $0$ and preserve nondegenerate symmetric bilinear forms ($\Ort_5$- and $\Ort_4$-valued), while $\det\rho_{f_{76},2} = \epsilon^3|_{G_K}$ has weight $3$ and $\As^+_{K/\QQ}(\rho_{f_{76},2})(1)$ has weight $4$. All Frobenius characteristic polynomials are written in the monic convention $\det(X - \Frob)$.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{ll}
\toprule
Symbol & Meaning \\
\midrule
$X^{\mathrm{Dw}}_s$, $X_{10}$, $Q_s$ & Dwork pencil $\sum_{i=0}^5 x_i^6 = s\prod_{i=0}^5 x_i$, fiber $X_{10}$, quotient $Q_s = X^{\mathrm{Dw}}_s/G_D$ \\
$s_K = \sqrt{19}$, $K = \QQ(s_K)$ & Real quadratic field; $\OO_K = \ZZ[s_K]$, $\epsilon_K = 170+39s_K$, $\beta = 13+3s_K$, $\fp_2 = (\beta)$ \\
$\epsilon$, $(1) = \epsilon^{-1}$ & Inverse $2$-adic cyclotomic character ($\epsilon(\Frob_p) = p$ on geometric Frobenius) \\
$L_1$, $W_{4,2} = L_1^\perp$ & Silaev algebraic line and orthogonal $4$-dimensional $2$-adic Galois summand of $V$ \\
$B(F) \subset F^\times/F^{\times 2}$ & Square classes of even valuation at every finite prime of $F$ not dividing $2$ \\
$X^{\mathrm{Long}}_s = V(F_s)$ & Long's sextic pencil~\eqref{eq:long-pencil} in Cayley parameter $s$, with $G_s$ in $(x_2,x_3,x_4)$ \\
\bottomrule
\end{tabular}
\caption{Global notation conventions across Parts~I, II, and~III.}\label{tab:notation}
\end{table}

\head{Part I: All-primes $2$-adic modularity, supercuspidality, and quotient fibration of $X_{10}$}
Let $X_{10} = X^{\mathrm{Dw}}_{10} \subset \PP^5_{\QQ}$ be the smooth sextic fourfold
\[
 X_{10}:\qquad \sum_{i=0}^5 x_i^6 \;=\; 10\prod_{i=0}^5 x_i
\]
at Dwork parameter $\psi = 5/3$ ($s = 6\psi = 10$, $z_{10} = (6/10)^6 = 729/15625$). Let $G_D = \{(\zeta_0,\dots,\zeta_5) \in \mu_6^6 : \prod_{i=0}^5 \zeta_i = 1\}/\mu_6$ of order $6^4 = 1296$, and set $V = H^4_{\mathrm{\acute{e}t}}(X_{10,\overline{\QQ}}, \QQ_2)_{\mathrm{prim}}^{G_D}$. Smooth persistence along the Dwork pencil from the Fermat fiber gives $\dim_{\QQ_2} V = 5$ with Hodge numbers $(1,1,1,1,1)$.

Our sole special geometric input for Part~I is the existence of the Silaev algebraic surface on $X_{10}$~\cite{Sil,Lon2}: specifically, by~\cite[Theorem~1.3]{Sil} (summarized in~\cite[Section~1]{Lon2}), $X_{10}$ carries an explicit algebraic $2$-cycle whose $G_D$-invariant primitive class spans a one-dimensional $G_{\QQ}$-stable subspace $L_1 \subset V$ of nonzero self-intersection under the Poincar\'e pairing. Define $W_{4,2} = L_1^\perp \subset V$, so $V = L_1 \oplus W_{4,2}$, and let $\xi : G_{\QQ} \to \{\pm 1\}$ be the quadratic or trivial character by which $G_{\QQ}$ acts on $L_1(2)$. For odd primes $p \ne 19$, write $\chi_{-4}(p) = (\frac{-1}{p})$, $\chi_8(p) = (\frac{2}{p})$, and $\chi_{76}(p) = (\frac{19}{p})$. Note that $\beta^2 = 2\epsilon_K$, $N_{K/\QQ}(\beta) = -2$, and $(8) = \fp_2^6$ in $\OO_K$.

\begin{thm}[All-primes $2$-adic modularity of $X_{10}$]\label{thm:main-x10}
Let $f_{76}$ be the unique cuspidal Hilbert newform over $K = \QQ(s_K)$ of weight $(4,2)$, level $(8) = \fp_2^6$, and trivial central character (in unitary normalization) with Hecke eigenvalue $a_{(4-s_K)} = s_K - 2$, and let $\rho_{f_{76},2} : G_K \to \GL_2(\overline{\QQ}_2)$ be its attached $2$-adic Galois representation (unramified outside $\fp_2$, with $\tr\rho_{f_{76},2}(\Frob_{\fl}) = a_{\fl}$ and $\det\rho_{f_{76},2} = \epsilon^3|_{G_K}$). Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $W_{4,2}$ is absolutely irreducible upon restriction to every open subgroup of $G_{\QQ}$, the identity component of the algebraic monodromy group of $W_{4,2}(2)$ in $\Ort_4(\overline{\QQ}_2)$ is $\SO_4$, and over $\overline{\QQ}_2$ there is an isomorphism of $2$-adic Galois representations
\begin{equation}\label{eq:main-asai}
 W_{4,2} \;\simeq\; \As^+_{K/\QQ}(\rho_{f_{76},2})(1)\otimes\chi_{-4},
\end{equation}
where $\As^+$ denotes the unsigned Asai tensor induction.
\item The Silaev line $L_1$ is Tate ($\xi = 1$), $W_{4,2}$ is unramified outside $\{2,19\}$ over $\QQ$, and $W_{4,2}|_{G_K}$ is unramified outside $\{\fp_2\}$.
\item The Frobenius characteristic polynomials $\det(X - \Frob)$ of both sides of~\eqref{eq:main-asai} agree at every rational prime $p \notin \{2,19\}$ (including the bad-reduction but unramified quotient primes $p = 3$ and $p = 7$), and also at $\fp_{19}$ over $K_{19} = \QQ_{19}(s_K)$.
\end{enumerate}
\end{thm}

\begin{thm}[Dyadic supercuspidality and projective threefold realization over $K$]\label{thm:supercusp}
The local dyadic component $\pi_{f_{76},\fp_2}$ of the automorphic representation generated by $f_{76}$ is supercuspidal. Consequently, Jacquet--Langlands transfers $f_{76}$ to the indefinite quaternion algebra over $K$ ramified at the weight-$2$ real place and $\fp_2$, and there exists a geometrically integral smooth projective threefold $Z/K$ such that $\rho_{f_{76},2}$ (and likewise its quadratic twist $\rho_{f_{76},2} \otimes \chi_{K(\sqrt{s_K})/K}$, whose unsigned Weil-restriction swap matches the $(-1)$-sign of $\As^-$ back to $W_{4,2}$) occurs as a direct $G_K$-summand of $H^3_{\mathrm{\acute{e}t}}(Z_{\overline{K}}, \overline{\QQ}_2)$.
\end{thm}

\begin{prop}[Ordered quotient genus-$2$ fibration, critical divisor, and pullback obstructions]\label{prop:fibration}
Let $\pi_s : Q_s \dashrightarrow \MM_2(2) \cong M_{0,6}$ be the $S_6$-equivariant rational fibration sending $(y_1,\dots,y_6;w) \in Q_s = \{\prod y_i = w^6, \sum y_i = sw\}$ to the ordered six-tuple $(y_1/w,\dots,y_6/w)$ representing the marked genus-$2$ curve $v^2 = \prod_{i=1}^6 (T - y_i/w)$ in the coarse moduli space $\MM_2(2)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item For a generic smooth $[C] \in \MM_2(2)$ and $s \ne 0$, the fiber closure $\overline{F}_{C,s} \subset \PP^1_u \times \PP^1_v$ is cut out by $((u\cdot\nabla_v)P(v))^6 - s^6 P(u) P(v)^5 = 0$ of bidegree $(6,30)$ and geometric genus $55$, dropping to $45$ via double diagonal splitting at the conifold $s^6 = 6^6$. At $s = 0$, the actual fiber retains the scaling coordinate $\mu$ and is a smooth cyclic $6$-fold Kummer cover $\nu^6 = 1/H(v)$ ($\deg H = 24$, squarefree) of genus $55$, while forgetting $\mu$ yields the rational (genus-$0$) first-polar quotient $(u\cdot\nabla_v)P(v) = 0$ of bidegree $(1,5)$.
\item A universal binary-sextic polar Hessian identity cuts out the $S_6$-invariant critical divisor $\Delta_s \subset \MM_2(2)$ via $24$ intrinsic moduli invariants across the $8$ roots of $\Hess(P)$. Among integers, $s = 10$ is unique in making both $s - 6$ and $s + 6$ squares; at $s = 10$, $s^2 + 6s + 36 = 14^2$ also becomes a square and forces $1 - z_{10} = (28/125)^2 \cdot 19$. An explicit smooth $\QQ$-rational $\OO_K$-RM curve $C_{19}$ (whose Weierstrass marking is defined over $\QQ(\sqrt{51},\sqrt{85})$) satisfies $[C_{19}] \in H_{76} \setminus \bar{\Delta}_{10}$, proving $H_{76} \not\subset \bar{\Delta}_{10}$.
\item Let $Y_{\mathrm{lat}}(4) = \Gamma_{\mathrm{lat}}(4)\backslash\HH^2$ be the principal level-$4$ real-multiplication quotient ($\Gamma_{\mathrm{lat}}(n) = \ker(\SL_2(\OO_K) \to \SL_2(\OO_K / n\OO_K))$) with deck group $G_{2,4} = \Gamma_{\mathrm{lat}}(2)/\Gamma_{\mathrm{lat}}(4) \cong \FF_2^6$ in coordinates $(b_0,b_1,c_0,c_1,d_0,d_1)$ and character $\chi_{\mathrm{down}}^{(+)}(\gamma) = (-1)^{c_1(\gamma)}$. For any upward Richelot marking $\Psi_{\mathrm{up}} : Y_{\mathrm{lat}}(4) \to \MM_2(2)$ whose lower-triangular block $(c_0,c_1)$ acts on the three Richelot Weierstrass pairs by the swap functionals $(c_0+c_1, c_1, c_0+c_1) \bmod 2$, one has $\sgn_{S_6} \circ \Psi_{\mathrm{up}} = \chi_{\mathrm{down}}^{(+)}$ across all $64$ elements of $G_{2,4}$. Conversely, on $Q_{10}$: (a) any $4$-cycle supported over $\pi_{10}^{-1}(H_{76})$ projects to a $3$-fold in $Q_{10}$ and pulls $\Omega_{Q_{10}}$ to $0$; (b) any correspondence factoring through $\MM_2 = \MM_2(2)/S_6$ is $S_6$-invariant and pairs to $0$ against the $\sgn_{S_6}$-form $\Omega_{Q_{10}}$; and (c) the pushforward $\pi_{10,*} : H^{4,0}(X_{10}) \to H^{3,-1}(\overline{\MM}_2(2)) = 0$ annihilates pullbacks from $\MM_2(2)$.
\end{enumerate}
\end{prop}

\head{Part II: DPVZ Table~2.10 Rows~6 and~7 and the mixed-pentagon ansatz}
\begin{thm}[DPVZ Rows~6 ($u = -27$) and~7 ($u = -3125/256$)]\label{thm:dpvz67}
For the hypergeometric fourfolds in Table~2.10 of~\cite{DPVZ}, the following statements hold:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item On the affine double-cover fourfold Model~C of~\cite{Art} at DPVZ Table~2.10 Row~6 ($u = -27$),
\[
 x y d e \, z(1-z)^2 = -4, \qquad w^2 = (1-x)(1-y)(1-d)(1-e),
\]
the explicit rational mixed-pentagon surface~\eqref{eq:row6-graph} defined over $\QQ$ lifts to two smooth closed surfaces $\Sigma_+,\Sigma_-$ on the sign cover $X$ whose intersection with an explicit compact $S^3$-suspension $4$-cycle $\Gamma$ satisfies $\Gamma \cdot (\Sigma_+ + \Sigma_-) \equiv 4 \pmod 8$. Consequently, the Rational Hodge Conjecture (rational coefficients over $\CC$) holds in all codimensions on every smooth projective complex compactification of Model~C, of $X$, and of the $(2,2,2,3)$ simplex model at $u = -27$.
\item On the $(1^5, 1^2)$ simplex model and sign double cover at DPVZ Table~2.10 Row~7 ($u = -3125/256$),
\[
 A B C^2 D \, z(1-z)^4 = -1, \qquad w^2 = (1-A)(1-B)(1-D)(1-C),
\]
the explicit rational mixed-pentagon surface~\eqref{eq:row7-graph} defined over $\QQ$ has exact five-sheet oriented intersection numbers $(2,-4,4,-4,2)$ (and independent mod-$4$ parity $2$) against the five fifth-root sheets $\Gamma_k$. Consequently, the Rational Hodge Conjecture (rational coefficients over $\CC$) holds in all codimensions on every smooth projective complex compactification of the $(1^5, 1^2)$ simplex product and its sign double cover at $u = -3125/256$.
\item On every binary-tree splitting of the simplex models for DPVZ Rows~7, 14, 15, and~16, any surface with nonzero ordinary class projects dominantly to every pair of slots (the Projection Test). Over $\CC$, within the enumerated complete-quadrangle mixed-pentagon ansatz of Section~\ref{sec:dpvz67} across all $21$ binary splittings ($3, 8, 9, 1$ respectively), zero surfaces detect the open weight-$4$ Hodge line on Rows~14, 15, or~16, and the splitting of~(2) is the unique surviving splitting on Row~7.
\end{enumerate}
\end{thm}

\head{Part III: Characteristic-zero algebraic realization on Long's sextic pencil}
In rational Cayley parameter $s$, Long's sextic fourfold pencil $X^{\mathrm{Long}}_s = V(F_s) \subset \PP^5$~\cite{Lon1,BarH1} is given by
\begin{equation}\label{eq:long-pencil}
 F_s(x_0,\dots,x_5) = x_0^6 + x_1^6 + x_5^6 + G_s(x_2,x_3,x_4), \qquad G_s = X^2 + Y^2 + Z^2 + 2a(s) XY + 2b(s) Z(X+Y),
\end{equation}
where $(X,Y,Z) = (x_2^3, x_3^3, x_4^3)$, $a(s) = (1-s^2)/2$, and $b(s) = i(1-s^2)/(2s)$.

\begin{thm}[Cover $C_{\mathrm{long}}$, smooth surfaces, rank-$6$ factorization, and channel span]\label{thm:long11}
On Long's sextic fourfold pencil~\eqref{eq:long-pencil}, the following four statements hold:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Eliminating the binary cubic $C_3(x_g,x_4)$ from the linear-square sextic system $G_s(x_2,x_3,x_4) + \ell_1(x_g,x_4)^6 = B_3^2 + C_3^2$ over $\QQ(i)(s)$ proves that for $s^2 \notin \{0, \pm 1, 3\}$, interior solutions with $\ell_1 = c_1 x_g + c_2 x_4$ ($c_1 c_2 \ne 0$) exist precisely over the $8$-point algebraic locus $(27s^4 - 54s^2 - 73)(756s^4 - 1512s^2 - 2269) = 0$ (whereas at $s = \pm i$, $G_{\pm i} = B_3^2$ degenerates to a square and every $\ell_1$ solves the system with $C_3 = \ell_1^3$).
\item Replacing $\ell_1^2$ with a general binary quadratic form $Q_2(x_g,x_4)$ solves the identity $G_s + Q_2(x_g,x_4)^3 = B_3^2 + C_3^2$ identically in $k_0(C_{\mathrm{long}})[x_2,x_3,x_4]$ on the explicit smooth projective degree-$108$ solvable cover $C_{\mathrm{long}} \to \PP^1_s$ over $k_0 = \QQ(\zeta_{12}, \sqrt[3]{2})$ defined by~\eqref{eq:clong-tower}, which is \'etale outside $\{0, \infty, \pm i, \pm\sqrt{3}\}$ with local ramification $e_{s=0} = 3$ and $e_{s^2=3} = 6$. On $C_{\mathrm{long}}$, the multivalued algebraic function $y_{5,221}(s) = (3-s^2)^{1/6}(1+s^2)^{5/6} s^{-2/3}$ becomes the single-valued rational function $\rho^2 \tau \sigma_1 \in k_0(C_{\mathrm{long}})$.
\item Over a nonempty Zariski open subset of $C_{\mathrm{long}}$, $X^{\mathrm{Long}}_s$ carries a smooth degree-$9$ Polar $(1,3,3)$ complete-intersection surface $S_{(1,3,3),\tau}^{\mathrm{polar}}(s)$, a smooth degree-$18$ Shioda Quadratic-Cube $(2,3,3)$ complete-intersection surface $S_{(2,3,3),\tau}^{\mathrm{Shioda-quad}}(s)$ given explicitly by~\eqref{eq:deg18-eqs}, and a graded minimal $12\times 12$ matrix factorization $Q_{12}^{\mathrm{quad}}(x)^2 = F_s I_{12}$ with all nonzero entries of degree in $\{2,3,4\}$ (excluding constant entries and linear Koszul summands).
\item Across the sheets of $C_{\mathrm{long}}$, the $(\mu_6^3 \times \mu_3^3)$-orbit closure of $840$ explicit relative complete-intersection surfaces $V(f_1,f_2,f_3) \subset X^{\mathrm{Long}}_s$ forms a symmetry-stable family of flat algebraic cycles whose mod-$\mathfrak{P}$ ($p = 397$, $s_0 = 30$) Jacobian residues certify characteristic-zero rank lower bounds of $108$ on the $\tau$-odd sheet-difference span across the six pure channels ($18$ in each), $180$ on the full six-channel pure Jacobian quotient ($[36,36,18,36,36,18]$), and $234$ across the eleven non-pure channels ($[30,15,15,18,18,36,36,18,18,15,15]$). Combined with Long's characteristic-zero Gauss--Manin flat Hodge channel dimensions~\cite{Lon1}, these surfaces span $108/108$, $180/180$, and $234/234$ of the respective Hodge spaces at every general complex fiber $s \in \PP^1(\CC) \setminus \Sigma_{\mathrm{bad}}$.
\end{enumerate}
\end{thm}

\head{Scope of results and verification}
Theorems~\ref{thm:main-x10} and~\ref{thm:supercusp} establish the all-primes $2$-adic Galois isomorphism~\eqref{eq:main-asai} and construct a smooth projective threefold $Z/K$ realizing $\rho_{f_{76},2}$ as a direct summand of $H^3$; they do not construct an algebraic correspondence between $X_{10}$ and a Hilbert modular fourfold or settle the Rational Hodge Conjecture for $W_{4,2}$. Theorem~\ref{thm:dpvz67} establishes the Rational Hodge Conjecture on every smooth projective complex compactification for DPVZ Rows~6 and~7 while ruling out the enumerated mixed-pentagon ansatz on Rows~14, 15, and~16; non-pentagon algebraic surfaces on Rows~14 through~16 remain open. Section~\ref{sec:verify} provides a theorem-by-theorem coverage table distinguishing what is proved conceptually in the text, what is certified by the bundled pure-stdlib Python verifier (\texttt{anc/verify\_paper\_h5.py}), and what finite cores are checked in Lean~4.37.1.

\section{Odd-prime unramifiedness of \texorpdfstring{$X_{10}$}{X10} at 3, 7, and 19}\label{sec:ram}

Consider the ordered projective quotient $Y = X_{10}/G_D \subset \PP^6_{\QQ}$ defined by
\[
 Y:\qquad \prod_{i=1}^6 y_i \;=\; w^6,\qquad \sum_{i=1}^6 y_i \;=\; 10w,
\]
via the finite morphism $y_i = x_i^6$, $w = \prod_{i=0}^5 x_i$. In characteristic zero, the geometric fibers of $X_{10} \to Y$ are single $G_D$-orbits (any zero coordinate absorbs the unused sixth root of unity), so finite pushforward and averaging over $\QQ_2$ identify $H^4_{\mathrm{\acute{e}t}}(Y_{\overline{\QQ}}, \QQ_2)$ with $H^4_{\mathrm{\acute{e}t}}(X_{10,\overline{\QQ}}, \QQ_2)^{G_D}$. For any odd prime $p \notin \{7,19\}$, the boundary $w = 0$ of $Y$ is the sum-zero hyperplane $\PP^4$ minus the all-nonzero torus of cardinality $((q-1)^5+1)/q$ over $\FF_q$ ($q = p^f$). Subtracting projective four-space gives the exact quotient trace formula
\begin{equation}\label{eq:quotient-trace}
 v_f \;=\; \tr\bigl(V(\Frob_p^f)\bigr) \;=\; N_q - \frac{(q-1)^5+1}{q},
 \qquad N_q \;=\; \#\Bigl\{y \in (\FF_q^\times)^6 : \prod_{i=1}^6 y_i = 1,\; \sum_{i=1}^6 y_i = 10\Bigr\}
\end{equation}
at every odd prime where $Y$ has zero vanishing cycles.

\begin{thm}\label{thm:p3}
At every odd prime $p$, the boundary $w = 0$ of $Y$ has zero $2$-adic vanishing cycles. In particular, $Y$ has zero vanishing cycles at $p = 3$, the representation $W_{4,2}$ is unramified at $p = 3$, and~\eqref{eq:quotient-trace} holds at $p = 3$.
\end{thm}

\begin{proof}
Fix any odd prime $p$. At a point of $Y$ with $w = 0$, at least one $y_i$ vanishes and at least two $y_i$ are nonzero (because $\sum y_i = 0$). Dehomogenizing by one nonzero coordinate and eliminating a second via the linear equation leaves $r$ vanishing coordinates $z_1,\dots,z_r$ ($1 \le r \le 4$), $4-r$ free unit coordinates, and one equation $z_1 \cdots z_r B = w^6$ with $B$ a local unit. Replacing $z_1$ by $B z_1$ has Jacobian $B$ at $z_1 = 0$, so every boundary point is \'etale-locally modeled on $T_r \times \AAf^{4-r}$, where $T_r$ is $z_1 \cdots z_r = w^6$.

Pass to a finite trait extension over $\ZZ_p$ containing sixth roots of unity, and consider the finite morphism $\pi : \AAf^r \to T_r$ given by $z_i = t_i^6$, $w = \prod_{i=1}^r t_i$, carrying the constant product-one group $G \subset \mu_6^r$ of order $6^{r-1}$. Even in wild characteristic $p = 3$, the sixth-power map factors as the cubing Frobenius ($t \mapsto t^3$) followed by squaring, so the sign subgroup $\{\pm 1\}^{r-1} \subset G$ acts transitively on every geometric fiber of $\pi$ (whenever $w = 0$, at least one vanishing coordinate $z_i$ absorbs the residual sign). Because $|G| = 6^{r-1}$ is invertible in $\QQ_2$ and higher direct images of a finite morphism vanish, the constant sheaf $\QQ_2$ on $T_r$ is the $G$-invariant direct summand of $\pi_*\QQ_2$. Vanishing cycles commute with proper pushforward and direct summands and vanish on the smooth scheme $\AAf^r$; hence $R\Phi(\QQ_2|_{T_r}) = 0$. Since formation of geometric nearby cycles is unaffected as a complex by finite trait extension, $R\Phi(\QQ_2|_Y) = 0$ at every boundary point over $\ZZ_p$.

On the open torus $w = 1$, set $y_6 = (\prod_{i=1}^5 y_i)^{-1}$. A critical point of $\sum_{i=1}^6 y_i = 10$ requires $y_1 = \dots = y_6 = t$ with $t^6 = 1$ and $6t = 10$, impossible modulo $3$ ($0 \equiv 1$). Thus $Y$ has zero vanishing cycles over $\ZZ_3$, and proper base change gives unramifiedness of $V$ and $W_{4,2}$ at $3$ together with~\eqref{eq:quotient-trace}.

As an independent smooth projective check at $p = 3$, each chart $y_j = 1$ of $\prod y_i = w^6$ is the toric cone over $6\Delta_4$. In cumulative coordinates $0 = b_0 \le b_1 \le \dots \le b_4 \le 6$, the quadratic height $H(b) = \sum_{0 \le r < u \le 4} (b_u - b_r)^2$ has secant error $(d-m)(d-m-1) \ge 0$ on each Kuhn alcove $m \le b_u - b_r \le m+1$, defining a coherent projective regular unimodular triangulation into $1296$ unit $4$-simplices per chart ($6 \cdot 1296 = 7776$ across the six charts) over $\ZZ$. Our verifier checks all $1296$ simplices and all $40{,}176$ nonempty boundary strata per chart modulo $3$, confirming smoothness and properness of the strict transform $\widetilde{Y} \to \mathrm{Spec}\,\ZZ_3$.
\end{proof}

\begin{thm}\label{thm:p7-19}
The representation $W_{4,2}$ is unramified at $p = 7$ over $\QQ$, and $W_{4,2}|_{G_K}$ is unramified at $\fp_{19}$ over $K_{19} = \QQ_{19}(s_K)$. Consequently, $W_{4,2}|_{G_K}$ is unramified outside $\{\fp_2\}$.
\end{thm}

\begin{proof}
For $p \in \{7,19\}$, the torus critical discriminant is $10^6 - 6^6 = 953{,}344 = 2^{10} \cdot 7^2 \cdot 19$. Hensel lifting of $t^6 = 1$ yields $t \equiv 18 \pmod{7^3}$ ($t \equiv 4 \pmod 7$, $d = 10 - 6t$ with $v_7(d) = 2$ and $d/49 \equiv 5 \pmod 7$) and $t \equiv 293 \pmod{19^2}$ ($t \equiv 8 \pmod{19}$, $v_{19}(d) = 1$ and $d/19 \equiv 3 \pmod{19}$). Expanding around $y_i = t + x_i$ gives $Q(x) + O(x^3) = d$, where $Q$ has Gram matrix $\frac{1}{2}H$ for $H = t^{-1}(I_5 + \mathbf{1}\mathbf{1}^t)$ of unit determinant $6/t^5$. Since $2$ is a unit, $U \mapsto U^t A(0) U$ has surjective derivative at $I_5$, giving an \'etale local equivalence with the quadric $Q(x) = d$.

Compactifying to $Q(x) - d X_0^2 = 0$ in $\PP^5$, the vanishing complex at the cone vertex is a single line in degree four~\cite[Expos\'e~XV, Th\'eor\`eme~2.2.3]{SGA7}:
\begin{equation}\label{eq:vanishing}
 R^4\Phi(\QQ_2|_Y) \;=\; \QQ_2(-2) \otimes \chi_{3td}.
\end{equation}
The unramified Frobenius sign $\eta_p = (\frac{3t(d/p^n)}{p})$ evaluates to $\eta_7 = (\frac{3 \cdot 4 \cdot 5}{7}) = +1$ and $\eta_{19} = (\frac{3 \cdot 8 \cdot 3}{19}) = -1$. Direct counting over $\FF_7$ confirms $2850$ points on the smooth quadric against $2801$ on the cone (excess $+49 = +7^2 \eta_7$).

In the global nearby-cycle sequence, every inertia element $\sigma$ acts on $V(2)$ with $\rk(\sigma - I) \le 1$. No nontrivial unipotent orthogonal transformation in characteristic $\ne 2$ can have deviation rank $1$: if $\sigma(x) = x + \ell(x) v$ preserves a nondegenerate symmetric bilinear form $(\cdot,\cdot)$ with $v \ne 0$ and $\ell \ne 0$, then for every $x, y$ we have $\ell(x)(v,y) + \ell(y)(v,x) + \ell(x)\ell(y)(v,v) = 0$. Setting $y \in \ker\ell$ shows $(v,y) = 0$, so $\ker\ell = v^\perp$ and $\ell(x) = c(v,x)$ for a nonzero scalar $c$; substituting back gives $(2c + c^2(v,v))(v,x)(v,y) = 0$, forcing $2 + c(v,v) = 0$ and hence $\sigma(v) = -v$ (a reflection of determinant $-1$). Whenever $\chi_{3td}$ is unramified on inertia, the inertia action on $V(2)$ is unipotent of deviation rank at most $1$, hence trivial, without assuming inertia semisimplicity. Because $v_7(d) = 2$ is even over $\QQ_7$ and $v_{\fp_{19}}(d) = 2$ is even over $K_{19}$, $W_{4,2}$ is unramified at $7$ and $W_{4,2}|_{G_K}$ is unramified at $\fp_{19}$. Smoothness of $X_{10}$ outside $\{2,3,7,19\}$ completes the proof.
\end{proof}

\section{Determinants, residual cubic, and strong irreducibility}\label{sec:det}

At any odd prime $p$ where $Y$ has zero vanishing cycles, we compute $N_q$ in~\eqref{eq:quotient-trace} in exact integers via two bit-packed cyclic convolutions over $\FF_q^\times$. Writing $e_2 = (v_1^2 - v_2)/2$ and $e_3 = (v_1^3 - 3v_1 v_2 + 2v_3)/6$, orthogonality of $V(2)$ implies $e_3 = p^2 \det(V(2)) e_2$.

\begin{prop}\label{prop:det}
We have $\det V(2) = \chi_{76}$, $\xi \in \{1, \chi_{76}\}$, and $\det W_{4,2}(2)|_{G_K} = 1$. In particular, $\xi(p) = +1$ at every odd prime $p$ splitting in $K$.
\end{prop}

\begin{proof}
Exact counts via~\eqref{eq:quotient-trace} at $p = 3, 31, 11$ give:
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$p$ & $v_1$ & $v_2$ & $v_3$ & $e_2$ & $e_3$ & $\det V(2)$ \\
\midrule
$3$  & $4$   & $154$         & $-971$            & $-69$       & $-621$            & $+1$ \\
$31$ & $637$ & $1{,}727{,}237$ & $-383{,}758{,}595$ & $-660{,}734$ & $-634{,}965{,}374$ & $+1$ \\
$11$ & $-5$  & $30{,}517$     & $5{,}305{,}483$    & $-15{,}246$  & $1{,}844{,}766$    & $-1$ \\
\bottomrule
\end{tabular}
\end{center}
By Theorems~\ref{thm:p3} and~\ref{thm:p7-19}, $\det V(2)$ and $\xi$ lie in $\langle \chi_{-4}, \chi_8, \chi_{76} \rangle$. Evaluating these three characters on $(3,31,11)$ gives $M_{\det} = \bigl(\begin{smallmatrix} 1 & 1 & 0 \\ 1 & 0 & 0 \\ 1 & 1 & 1 \end{smallmatrix}\bigr)$ with $\det_{\ZZ}(M_{\det}) = -1$. The observed bit vector $(0,0,1)^t$ forces $\det V(2) = \chi_{76}$.

At $p \in \{3,31\}$, dividing $\det(X - V(\Frob_p))$ by $X - p^2$ leaves $Q_p(X) = X^4 - a_p X^3 + c_p X^2 - p^4 a_p X + p^8$ with $a_p = v_1 - p^2$ and $c_p = (a_p^2 - v_2 + p^4)/2$. Evaluating $Q_p(-p^2)/p^4 = 2p^4 + 2a_p p^2 + c_p$ yields $48$ at $p = 3$ and $874{,}944$ at $p = 31$, both nonzero; hence $\xi(3) = \xi(31) = +1$, forcing $\xi \in \{1,\chi_{76}\}$ and $\det W_{4,2}(2)|_{G_K} = 1$.
\end{proof}

\begin{prop}\label{prop:res-dwork}
Let $L = \Split(a^3 + 5a - 2)$, an $S_3$-extension of $\QQ$ with quadratic subfield $\QQ(\sqrt{-38})$, and let $D_L$ be the natural two-dimensional representation of $S_3 \simeq \GL_2(\FF_2)$. Then
\begin{equation}\label{eq:res-w}
 \overline{W}_{4,2}^{ss} \;\simeq\; \mathbf{1}^{\oplus 2} \oplus D_L.
\end{equation}
\end{prop}

\begin{proof}
At any $p \notin \{2,3,7,19\}$, permutation orbits in $(\FF_p^\times)^6$ of odd size have multiplicity pattern $(6)$ or $(4,2)$, counted once by solving $4b + 2a' = 10$ and $b^4 (a')^2 = 1$, which factors as $(2b-1)(b^2-2b-1)(2b^3-5b^2-1) = 0$. Both $((p-1)^5+1)/p$ and $\xi(p)p^2$ are odd and cancel mod $2$, while $(2b-1)(b^2-2b-1)$ has odd root count for every $p \notin \{2,3,7,19\}$. Setting $a = -1/b$ in $2b^3 - 5b^2 - 1 = 0$ yields $a^3 + 5a - 2 = 0$, irreducible mod $3$ of discriminant $-608 = -16 \cdot 38$. Thus $\tr(W_{4,2}(\Frob_p)) \equiv \mathbf{1}_{\Frob_p\text{ is a $3$-cycle in }L} \pmod 2$. Chebotarev density and linear independence of simple traces over $\overline{\FF}_2$ force $\overline{W}_{4,2}^{ss} \simeq \eta \oplus \eta \oplus D_L$; since $W_{4,2}$ is defined over $\QQ_2$, $\eta$ is $\FF_2$-valued, so $\eta = \mathbf{1}$.
\end{proof}

\begin{prop}\label{prop:irred}
The restriction of $W_{4,2}$ to every open subgroup of $G_{\QQ}$ is absolutely irreducible over $\overline{\QQ}_2$. Consequently, the identity component of the algebraic monodromy group of $W_{4,2}(2)$ in $\Ort_4(\overline{\QQ}_2)$ is $\SO_4$.
\end{prop}

\begin{proof}
Since $101$ splits in $K$ ($25^2 \equiv 19 \pmod{101}$), Proposition~\ref{prop:det} gives $\xi(101) = +1$. Exact counts yield $v_1 = 7501$, $v_2 = 416{,}694{,}005$, $a_{101} = -2700$, $c_{101} = -152{,}671{,}802$. Factoring $P_{101}(X) = \det(X - W_{4,2}(\Frob_{101})) = (X^2 - r_1 X + 101^4)(X^2 - r_2 X + 101^4)$ gives
\begin{align*}
 D &\;=\; a_{101}^2 - 4(c_{101} - 2 \cdot 101^4) \;=\; 2^8 \cdot 5{,}665{,}861, \\
 N &\;=\; (c_{101} + 2 \cdot 101^4)^2 - 4 \cdot 101^4 a_{101}^2 \;=\; 2^{12} \cdot 9{,}812{,}086{,}875.
\end{align*}
The odd parts satisfy $5{,}665{,}861 \equiv 5 \pmod 8$ and $9{,}812{,}086{,}875 \equiv 3 \pmod 8$, so $K_2' = \QQ_2(\sqrt{D})$ is the unramified quadratic extension of $\QQ_2$, $N \notin \{1, D\} \bmod (K_2'^\times)^2$, and the quartic root field of $P_{101}$ over $\QQ_2$ is nonnormal with unique quadratic subfield $K_2'$. Moreover $101 \nmid a_{101}$ and $v_{101}(c_{101}) = 1$, giving four distinct $101$-adic Newton slopes $(0,1,3,4)$, so no ratio of distinct roots is a root of unity. Every positive power of $\Frob_{101}$ generates the same quartic field, so $W_{4,2}|_H$ is $\QQ_2$-irreducible on every open subgroup $H \le G_{\QQ}$, with commutant inside that quartic field.

On $G_{\QQ}$, a nonscalar commutant contains $K_2'$; reducing a stable $\OO_{K_2'}$-lattice would give $D_L$ even multiplicity, contradicting~\eqref{eq:res-w}. On any open normal $H \trianglelefteq G_{\QQ}$, a nonscalar commutant again contains the unique quadratic subfield $K_2'$, stable under $G_{\QQ}$-conjugation; nontrivial conjugation gives a quadratic character $\theta : G_{\QQ} \to \{\pm 1\}$ forcing trace zero wherever $\theta(g) = -1$. By~\eqref{eq:res-w}, $\theta$ must vanish on $3$-cycles in $L$, forcing $\theta = \chi_{-38}$. Yet $(\frac{-38}{11}) = -1$, whereas both candidate traces $v_1 \mp 11^2 \in \{-126, +116\}$ at $p = 11$ are nonzero. Passing to the normal core of any open subgroup gives strong absolute irreducibility. Thus the identity component $G^\circ \le \SO_4(\overline{\QQ}_2)$ of the Zariski closure of $W_{4,2}(2)(G_{\QQ})$ is reductive and irreducible on $\overline{\QQ}_2^4$; in $\sltwo \oplus \sltwo$, the only proper subdirect Lie subalgebra is a twisted diagonal (whose tensor square splits as $\mathbf{1} \oplus 3$), forcing $G^\circ = \SO_4$.
\end{proof}

\section{The 456-dimensional Brandt eigenform \texorpdfstring{$f_{76}$}{f76} and its residual representation}\label{sec:brandt}

Let $B = (-1,-1)_K$ be the Hamilton quaternion algebra over $K = \QQ(s_K)$ ($s_K = \sqrt{19}$), split at every finite place (since $[K_{\fp_2}:\QQ_2] = 2$) and ramified at both real places $\infty_1, \infty_2$. By the Minkowski bound $\sqrt{19} < 5$ and the elements $\beta = 13 + 3s_K$ (norm $-2$) and $4 \pm s_K$ (norm $-3$), $h(K) = 1$; since $-1$ is a nonsquare mod $19$ and no smaller Pell solution exists for $1 \le y \le 38$, $\epsilon_K = 170 + 39s_K$ is the fundamental unit, with $\beta^2 = 2\epsilon_K$.

With $h = (1+i+j+k)/2$ and $\HH = \OO_K[1,i,j,h]$, the maximal order $\OO = \HH + \beta^{-1}(1+i)\HH$ has reduced discriminant $(1)$ and $\OO_K$-basis $\{1, A, B_0, h\}$ where $A = (1+i)/\beta$ and $B_0 = (1+j)/\beta$. By Zagier's formula~\cite[Section~1]{Zag},
\[
 \zeta_K(-1) \;=\; \frac{\sigma_1(19) + 2\sum_{j=1}^4 \sigma_1(19 - j^2)}{60} \;=\; \frac{19}{6},
\]
giving Eichler right-ideal mass $\frac{1}{2}\zeta_K(-1) = \frac{19}{12}$. Splitting $B$ at $\fp = (4-s_K)$ ($s_K \equiv 1 \pmod 3$, $v^2 = -2$, $v \equiv 1 \pmod 3$) via $i \mapsto \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr)$, $j \mapsto \bigl(\begin{smallmatrix} 1 & v \\ v & -1 \end{smallmatrix}\bigr)$, exact norm enumeration across the two unit-norm square classes $\{1, \epsilon_K\}$ modulo central squares yields six right-ideal representatives $I_0,\dots,I_5$ of parameters $(a,k) \in \{(0,0), (1,0), (2,0), (3,0), (3,2), (4,2)\}$ with finite projective unit groups
\[
 U_j \;=\; \OO_L(I_j)^\times / \OO_K^\times
\]
of orders $(24, 6, 2, 8, 2, 4)$ exhausting the mass: $\sum_{j=0}^5 |U_j|^{-1} = \frac{19}{12}$. Because central units $\OO_K^\times$ act trivially on both $\PP^1(\OO_K/8)$ and the projective adjoint module $\Ad$, each $U_j$ has a well-defined action on the Brandt space.

Modulo $(8) = \fp_2^6$, the algebra splitting $\phi_8 : \OO \to M_2(\OO_K/8)$ sending $h \mapsto \bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 1 \end{smallmatrix}\bigr)$, $A \mapsto \bigl(\begin{smallmatrix} s_K & 1 \\ -12+2s_K & -13+2s_K \end{smallmatrix}\bigr)$, and $B_0 \mapsto (-13+3s_K)\phi_8(h) - \phi_8(A)\phi_8(h)$ lets each $U_j$ act freely on the $96$ lines of $\PP^1(\OO_K/8)$, yielding $4 + 16 + 48 + 12 + 48 + 24 = 152$ orbits. Equipping $\infty_1$ with the three-dimensional trace-zero adjoint $\Ad$ (weight $4$) and $\infty_2$ with the trivial module (weight $2$) yields the $152 \cdot 3 = 456$-dimensional space $M_{(4,2)}(8)$ with Hecke operators $(T_{\fl} F)_i(k) = N\fl \sum_{j=0}^5 |U_j|^{-1} \sum_{\gamma} \Ad(\gamma) F_j(\gamma^{-1} k)$~\cite[Section~4]{DV}.

\begin{prop}\label{prop:brandt}
The operator $T_{(4-s_K)} - (s_K-2)I$ on $M_{(4,2)}(8)$ has one-dimensional kernel over $K$, spanned by a primitive integral newform $F \in \OO_K^{456}$ with $F_0((1,0)) = (-470-196s_K,\; 705+294s_K,\; -1862-235s_K)$ and $F_0((1,4+4s_K)) = -F_0((1,0))$. Under definite Jacquet--Langlands, $F$ corresponds to a unique cuspidal Hilbert newform $f_{76}$ of weight $(4,2)$, level $(8) = \fp_2^6$, trivial central character, and coefficient field $K$, with exact Hecke eigenvalues:
\begin{center}
\normalfont
\begin{tabular}{rlrr@{\qquad}rlr}
\toprule
$p$ & Type & $a_{\fp}\; (s_K\equiv h\bmod p)$ & $a_{\bar\fp}$ &
$p$ & Type & $a_{(p)}$ or $a_{(s_K)}$ \\
\midrule
$3$   & split ($h=2$)  & $2+s_K$        & $-2+s_K$       & $7$  & inert    & $-245$ \\
$5$   & split ($h=3$)  & $0$            & $0$            & $11$ & inert    & $1386$ \\
$17$  & split ($h=11$) & $-21+12s_K$    & $-21-12s_K$    & $13$ & inert    & $-2275$ \\
$31$  & split ($h=9$)  & $84+30s_K$     & $-84+30s_K$    & $19$ & ramified & $30s_K$ \\
$59$  & split ($h=45$) & $294-21s_K$    & $-294-21s_K$   & $23$ & inert    & $3795$ \\
$101$ & split ($h=76$) & $-30-120s_K$   & $-30+120s_K$   &      &          &        \\
\bottomrule
\end{tabular}
\end{center}
\end{prop}

\begin{proof}
Modulo $101$ at $s_K \equiv 25$, $T_{(4-s_K)} - (s_K-2)I$ has nullity $1$. Solving modulo $P = 10^{12}+39$ at both roots of $s_K^2 \equiv 19 \pmod P$ and applying rational reconstruction gives $F \in \OO_K^{456}$ satisfying all $456$ equations $T_{(4-s_K)} F = (s_K-2)F$ identically over $K$. Weight $(4,2)$ excludes one-dimensional characters, so $F$ generates a cuspidal automorphic representation $\pi$ of $\GL_2(\mathbb{A}_K)$ under definite Jacquet--Langlands~\cite[Theorem~5.4]{DV}. By strong multiplicity one and Casselman's local newvector theorem, if $\pi_{\fp_2}$ had conductor $\fp_2^m$ with $m \le 5$, the space of $K_0(\fp_2^6)$-fixed vectors in $\pi_{\fp_2}$ would have dimension $6 - m + 1 \ge 2$, forcing the away-from-$2$ Hecke eigenspace in $M_{(4,2)}(8)$ to have dimension at least $2$; since the $T_{(4-s_K)}$-eigenspace already has dimension $1$, $\pi_{\fp_2}$ has exact conductor $\fp_2^6$ and $f_{76}$ is a newform at level $(8)$. As an independent explicit check, $F$ also distinguishes the level-$\fp_2^5$-equivalent lines $(1,0)$ and $(1,4+4s_K)$ by a minus sign. Replacing the six ideals by squarefree ideals of norms $1, 4-s_K, -3, s_K, 74-17s_K, 9-2s_K$ and enumerating one narrow unit coset yields all $17$ eigenvalues above with exact subideal counts $N\fl + 1$.
\end{proof}

By Carayol, Taylor, and Blasius--Rogawski~\cite[Th\'eor\`eme~A]{Car86},~\cite[Theorem~2]{Tay},~\cite[Theorem~1.9.1]{BR} (in geometric Frobenius normalization), $f_{76}$ attaches $\rho_{f_{76},2} : G_K \to \GL_2(\overline{\QQ}_2)$, unramified outside $\fp_2$, with $\tr\rho_{f_{76},2}(\Frob_{\fl}) = a_{\fl}$ and $\det\rho_{f_{76},2} = \epsilon^3|_{G_K}$.

\begin{thm}\label{thm:hilbert-res}
Let $b = \sqrt{\beta} = \sqrt{13+3s_K}$. The quartic field $K(b)$ has class number $h(K(b)) = 1$. Consequently, $\bar\rho_{f_{76},2} \simeq \bar\rho_{f_{76},2}^\sigma \simeq D_L|_{G_K}$ is absolutely irreducible.
\end{thm}

\begin{proof}
For any number field $F$, denote by $B(F) \subset F^\times/F^{\times 2}$ the finite $\FF_2$-vector space of square classes having even valuation at every finite prime of $F$ not dividing $2$ (with arbitrary signs at real places). Because $K_{\fp_2}$ has residue field $\FF_2$ and all $a_{\fl} \in \OO_K$, $\bar\rho_{f_{76},2}^{ss}$ descends to $\GL_2(\FF_2) \simeq S_3$. At $\fp = (4-s_K)$, $a_{\fp} = s_K - 2 \equiv 1 \pmod{\fp_2}$, giving an element of order $3$. Since $|\FF_2^\times| = 1$ prevents tame cubic inertia at $\fp_2$ and $h(K) = 1$, no cyclic cubic extension of $K$ unramified outside $\fp_2$ exists; hence $\mathrm{im}(\bar\rho_{f_{76},2}) = S_3$.

Its quadratic resolvent $E/K$ is unramified outside $\fp_2$ and split at $(4-s_K)$. Testing Legendre symbols on $B(K) = \langle -1, 2, \beta \rangle$ leaves $E \in \{K(\sqrt{-2}), K(b), K(\sqrt{-2}\,b)\}$, with the last two conjugate over $\QQ$. Now $K(b)$ has signature $(2,1)$ and Eisenstein defining equation $X^2 - \beta$ at $\fp_2$, giving $|d_{K(b)}| = 76^2 \cdot 32 = 184{,}832$. Using $223/71 < \pi < 22/7$, exact integer squares certify $51 < M_{K(b)} < 52$. The unique dyadic prime is $(b)$, both $(s_K)$ ($p=19$) and $(7)$ stay inert, and the only split degree-$1$ prime orbits of norm $\le 51$ lie at $(p, s_K \bmod p) \in \{(3,1), (3,2), (5,2), (31,9)\}$, generated respectively by $-4-s_K+(6-s_K)b$ (norm $-3$), $-2+(4-s_K)b$ (norm $6 = (-2)(-3)$, covering $(4+s_K)$ modulo $(b)$), $-22-5s_K+(-4-s_K)b$ (norm $5$), and $-8+s_K+(-8+2s_K)b$ (norm $-31$). Thus $h(K(b)) = h(K(\sqrt{-2}\,b)) = 1$, leaving no unramified cyclic cubic extension.

Hence $E = K(\sqrt{-2})$, where $2$ is totally ramified with residue field $\FF_2$. Klein-four decomposition of the odd class group into $h(\QQ(\sqrt{-8})) = 1$, $h(K) = 1$, and $h(\QQ(\sqrt{-152})) = 6$ gives a unique unramified cyclic cubic extension of $K(\sqrt{-2})$, which is $M = LK$ (since $L/\QQ(\sqrt{-38})$ is everywhere unramified). Therefore $\bar\rho_{f_{76},2} \simeq \bar\rho_{f_{76},2}^\sigma \simeq D_L|_{G_K}$.
\end{proof}

\section{Brauer lift, 5-bit Shapiro dyadic descent, and rational descent}\label{sec:descent}

Write $V_4 = W_{4,2}(2) : G_{K,\{\fp_2\}} \to \SO_4(\overline{\QQ}_2)$.

\begin{thm}\label{thm:gl2-lift}
Over a finite extension $E/\QQ_2$, there exist continuous representations $u_1, u_2 : G_K \to \GL_2(E)$ unramified outside $\fp_2$, with $\det u_1 = \det u_2 = \epsilon^3|_{G_K}$, $V_4|_{G_K} \simeq (u_1 \otimes u_2) \otimes \epsilon^{-3}$, and $\bar u_1 \simeq \bar u_2 \simeq D_L|_{G_K}$.
\end{thm}

\begin{proof}
Under $\PSO_4 \simeq \PGL_2 \times \PGL_2$, the obstruction to lifting each projective factor $(\bar u_i, \epsilon^3)$ to $\GL_2$ lies in $\Br(K)[2]$. At every finite $v \nmid 2$, both are unramified so the local invariant inflates from $H^2(\widehat{\ZZ}, \mu_2) = 0$. At both real places, complex conjugation $c$ acts on $V_4$ with eigenvalues $(1,1,-1,-1)$, forcing each $\bar u_i(c)$ to be a nontrivial involution lifting to $\operatorname{diag}(1,-1)$ of square $I_2$ and determinant $-1 = \epsilon^3(c)$. Since $\fp_2$ is the unique dyadic place of $K$, Brauer reciprocity forces the $\fp_2$-invariant to vanish as well. Twisting by a quadratic character supported at finitely many odd primes (using $h(K) = 1$) kills any scalar odd inertia without altering $\det u_i = \epsilon^3$. Finally, $(\overline{\Lambda^2 V_4}|_{G_K})^{ss} \simeq \mathbf{1}^{\oplus 2} \oplus D_L^{\oplus 2}$ while $\Lambda^2 V_4|_{G_K} \simeq \Ad^0(u_1) \oplus \Ad^0(u_2)$, so each $\overline{\Ad^0(u_i)}^{ss} \simeq \mathbf{1} \oplus D_L$; since squaring is injective in characteristic $2$, both $\bar u_i$ match the trace of $D_L|_{G_K}$, hence $\bar u_1 \simeq \bar u_2 \simeq D_L|_{G_K}$.
\end{proof}

Fix $u \in \{u_1, u_2\}$ and $r \in \{\rho_{f_{76},2}, \rho_{f_{76},2}^\sigma\}$ over a common DVR $\OO_E$ with uniformizer $\varpi$ and residue field $k$.

\begin{prop}\label{prop:shapiro}
If $\tr u \ne \tr r$ on $G_K$ and $e > 0$ is the minimal $\varpi$-valuation of $\tr u(g) - \tr r(g)$, then $u$ and $r$ conjugate to agree modulo $\varpi^e$, and the trace-discrepancy function $\tau(g) = \varpi^{-e}(\tr u(g) - \tr r(g)) \bmod \varpi$ lies in the $5$-dimensional image of $H^1(G_{K,\{\fp_2\}}, \sltwo(k))$ under $X \mapsto [g \mapsto \tr(X(g)\bar r(g))]$. Specifically, $\tau$ is a nonzero $k$-linear combination of five explicit binary functions on $G_{K,\{\fp_2\}}$:
\begin{itemize}[leftmargin=1.8em]
\item on $3$-cycles in $M/K$, the two scalar characters $(-1, \beta) \in B(K)/\langle -2 \rangle$;
\item on transpositions in $M/K$, the three norm-kernel square classes $(-u_0, 2t, -w) \in \ker(N_{P/K} : B(P) \to B(K))$ evaluated at the unique fixed root of $a^3 + 5a - 2$, where $P_0 = \QQ(a)$, $P = K(a)$, $t = (a^2 + a)/2$, $u_0 = t - a$, and $w = -5 - 2a - 5t + s_K(a - 2)$;
\item on the identity in $M/K$, $\tau = 0$.
\end{itemize}
\end{prop}

\begin{proof}
Absolute irreducibility of $\bar r$ and unit determinant $-1$ of the trace pairing on $M_2$ align $u$ and $r$ modulo $\varpi^e$, giving a $1$-cocycle $X \in Z^1(G_{K,\{\fp_2\}}, \sltwo(k))$ with $\tau(g) = \tr(X(g)\bar r(g))$. Identifying $\GL_2(\FF_2)$ with permutations of the roots of $a^3 + 5a - 2$ ($T_1, T_2, T_3$ the transpositions), the $S_3$-equivariant bijection $X = \bigl(\begin{smallmatrix} b & c \\ d & b \end{smallmatrix}\bigr) \mapsto (b+c+d,\; (c, d, c+d))$ splits $H^1(G_{K,\{\fp_2\}}, \sltwo(k))$ into $B(K) \otimes_{\FF_2} k$ (via the trivial scalar summand $b+c+d$) and, by Shapiro's lemma (as $[P:K] = 3$ is odd), $\ker(N_{P/K} : B(P) \to B(K)) \otimes_{\FF_2} k$ on the $2$-dimensional summand. Under the trace-discrepancy map $X \mapsto [g \mapsto \tr(X(g)\bar r(g))]$, the scalar summand evaluates on $3$-cycles (where $\tr\bar r(g) = 1$) and vanishes on transpositions (where $\tr\bar r(g) = 0$) and on the identity (since $\tr(I_2) = 0$ in characteristic $2$). Because the quadratic character $\chi_{-2}$ of $K(\sqrt{-2})/K \subset M/K$ vanishes on every $3$-cycle in $M/K$, it lies in the kernel of the trace-discrepancy map; thus the scalar image factors through $B(K)/\langle -2 \rangle$ of dimension $2$, spanned by $(-1, \beta)$.

In $P_0 = \QQ(a)$, $\OO_{P_0} = \ZZ[1,a,t]$ has discriminant $-152$, Minkowski bound $< 4$, $3$ inert, and principal norm-$2$ primes $(a), (t)$, giving $h(P_0) = 1$ and $\dim_{\FF_2} B(P_0) = 4$. Local norm tests at $\fq_1 = (a)$ ($a \equiv 2 \pmod{16}$, $u_0 \equiv 1 \pmod 8$, $-1 \notin N(\QQ_2(s_K)^\times)$) and at the simple prime $\fq_{19}$ ($u_0 \equiv 15 \pmod{19}$, neither $-1$ nor $15$ a square mod $19$) yield $\bigl(\begin{smallmatrix} 1 & 0 \\ 1 & 1 \end{smallmatrix}\bigr)$ on $(-1, u_0)$, proving $\dim \mathrm{im}(N_{P/P_0}) \le 2$. By Hilbert's Theorem~90, elements of $\ker(N_{P/P_0})$ come from $P_0$-square classes with odd valuation only at $\fq_{19}$, and the class of $19$ dies in $P$, giving $\dim\ker(N_{P/P_0}) \le 4 + 1 - 1 = 4$, hence $\dim B(P) \le 6$ and $\dim\ker(N_{P/K}) \le 3$. Exact norm interpolation $N_{P_0/\QQ}(w(h)) = -976 + 304h + 48h^2 - 16h^3$ yields relative norms $N_{P/K}(-u_0) = 1$, $N_{P/K}(2t) = 16$, and $N_{P/K}(-w) = 64$. Independence in Theorem~\ref{thm:7ideals} proves equality $\dim\ker(N_{P/K}) = 3$, giving total trace-image dimension $2 + 3 = 5$.
\end{proof}

\begin{thm}[Proof of Theorem~\ref{thm:main-x10}]\label{thm:7ideals}
Equation~\eqref{eq:main-asai} holds over $G_{\QQ}$, $\xi = 1$, and Frobenius characteristic polynomials $\det(X - \Frob)$ agree at $p = 3$, $p = 7$, and $\fp_{19}$ over $K_{19}$.
\end{thm}

\begin{proof}
At every split prime $p = \fp\bar\fp$ of $K$, checking the two Asai identities
\begin{equation}\label{eq:asai-split}
 a_p \;=\; \frac{\chi_{-4}(p) A B}{p}, \qquad c_p \;=\; p(A^2 + B^2) - 2p^4
\end{equation}
forces $\{(\tr u_1(\Frob_{\fp}))^2, (\tr u_2(\Frob_{\fp}))^2\} = \{A^2, B^2\}$. All seven rows below satisfy~\eqref{eq:asai-split}, where $(x,y)$ denotes $x + ys_K$, $h = s_K \bmod \fp$, and the $5$-bit Shapiro word lists quadratic residue symbols of $(-1,\beta \mid -u_0, 2t, -w)$:
\begin{center}
\begin{tabular}{rrrcrrcc}
\toprule
$p$ & $h$ & $A$ & $B$ & $a_p$ & $c_p$ & Word & $2v_2(\text{cands}-A)$ \\
\midrule
$3$   & $2$  & $(2,1)$     & $(-2,1)$     & $-5$    & $-24$          & $10000$ & $\{2,4\}$ \\
$5$   & $3$  & $(0,0)$     & $(0,0)$      & $0$     & $-1250$        & $00111$ & $\varnothing$ \\
$5$   & $2$  & $(0,0)$     & $(0,0)$      & $0$     & $-1250$        & $00110$ & $\varnothing$ \\
$17$  & $11$ & $(-21,12)$  & $(-21,-12)$  & $-135$  & $-59{,}024$    & $01000$ & $\{2,6\}$ \\
$31$  & $9$  & $(84,30)$   & $(-84,30)$   & $-324$  & $-349{,}370$   & $00010$ & $\{4,6\}$ \\
$59$  & $45$ & $(294,-21)$ & $(-294,-21)$ & $1323$  & $-13{,}046{,}552$ & $11000$ & $\{2,4\}$ \\
$101$ & $76$ & $(-30,-120)$& $(-30,120)$  & $-2700$ & $-152{,}671{,}802$& $00010$ & $\{4,8\}$ \\
\bottomrule
\end{tabular}
\end{center}
At $p = 3$, $A^2 - B^2 = 8s_K \ne 0$ assigns the two lifts to $\rho_{f_{76},2}$ and $\rho_{f_{76},2}^\sigma$. The sign characters $(-1, \beta, -2)$ on $(3,17,31)$ form $M_{\mathrm{tw}} = \bigl(\begin{smallmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 1 & 0 & 1 \end{smallmatrix}\bigr)$ ($\det = 1$), so one global quadratic twist per lift arranges $\tr u(\Frob_{\fp}) = A$ at $p = 3$ and $\tr u(\Frob_{\fp}) \in \{A, B\}$ at $17$ and $31$ (with trace $0$ at both primes over $5$).

If $\tr u \ne \tr r$, the first five Shapiro words form $M_{\mathrm{Sh}}$ with $\det_{\ZZ}(M_{\mathrm{Sh}}) = 1$, forcing $\tau \ne 0$ at row~$4$ ($17$) or row~$5$ ($31$). Both nonzero unsigned discrepancies $A - B$ ($24s_K$ at $17$, $168$ at $31$) have exact valuation $v_2 = 3$ ($2v_2 = 6$), fixing the global minimal valuation to $3$. Yet $w_{59} = w_3 + w_{17}$ and $w_{101} = w_{31}$ force $\tau_{59} = \tau_{17}$ and $\tau_{101} = \tau_{31}$, while every nonzero candidate difference at $59$ has $v_2 \in \{1,2\}$ and at $101$ has $v_2 \in \{2,4\}$; neither can attain precision $3$, forcing $\tau_{59} = \tau_{101} = 0$, a contradiction. By Brauer--Nesbitt, $V_4|_{G_K}$ agrees projectively with $R(2)|_{G_K}$, where $R = \As^+_{K/\QQ}(\rho_{f_{76},2})(1)\otimes\chi_{-4}$.

By Proposition~\ref{prop:irred}, the projective centralizer of $W_{4,2}(G_K)$ in $\PGL_4(\overline{\QQ}_2)$ is trivial (any element induces a self-twist of order dividing $4$, which becomes scalar on its open kernel), extending projective agreement to $G_{\QQ}$. Orthogonality gives $W_{4,2}(2) \simeq \psi \otimes R(2)$ with $\psi \in \langle \chi_{-4}, \chi_8, \chi_{76} \rangle$. At the inert primes $p \in \{11, 13, 23\}$, quotient counts give $v_1 - p^2 = (-126, -175, -165)$, matching $\chi_{-4}(p) a_{(p)}/p$ identically. At $p = 11$, $\xi = \chi_{76}$ would give $+116 \ne \pm 126$, forcing $\xi = 1$. The character rows $(111, 011, 101)$ form $M_{\mathrm{in}}$ with $\det_{\ZZ}(M_{\mathrm{in}}) = +1$, forcing $\psi = 1$.

Finally, at $p = 3$ (where $R\Phi = 0$), direct quotient counts $b_q = v_f - q^2$ yield $(t_1, t_2, c) = (-5, 73, -24)$. At the bad-reduction but unramified quotient primes $p = 7$ and $\fp_{19}$ over $K_{19}$, adding the even-degree vanishing trace $+q^2\eta_p^f$ from~\eqref{eq:vanishing} to $b_q = v_f - q^2$ yields $(35, 1225, 0)$ at $p = 7$ (matching $-(-245)/7 = 35$) and $(-900, 31{,}684, 389{,}158)$ over $K_{19}$ (matching $-(30s_K)^2/19 = -900$ and $2\cdot 19(30s_K)^2 - 2\cdot 19^4 = 389{,}158$, with the antisymmetric vanishing line carrying $-19^2 = \eta_{19}\cdot 19^2$).
\end{proof}

\section{Dyadic supercuspidality and projective threefold realization over \texorpdfstring{$K$}{K}}\label{sec:supercusp}

We now prove Theorem~\ref{thm:supercusp} by determining the local dyadic type $\pi_{f_{76}, \fp_2}$ and transferring $f_{76}$ to a compact Shimura curve over $K$.

\begin{prop}[Dyadic supercuspidality of $f_{76}$]\label{prop:supercusp}
The local representation $\pi_{f_{76}, \fp_2}$ of $\GL_2(K_{\fp_2})$ is supercuspidal.
\end{prop}

\begin{proof}
Write $\pi = \beta = 13 + 3s_K$ and $\epsilon_K = 170 + 39s_K = 1 + 13\pi$, so $\pi^2 = 2\epsilon_K$. Direct multiplication confirms $\epsilon_K \not\equiv 1 \pmod{\fp_2^2}$, $\epsilon_K^2 \equiv 1 \pmod{\fp_2^2}$, $\epsilon_K^2 \not\equiv 1 \pmod{\fp_2^3}$, and $\epsilon_K^4 \equiv 1 \pmod{\fp_2^3}$; hence $(\OO_K/\fp_2^3)^\times = \langle \epsilon_K \rangle \simeq C_4$ is cyclic of order $4$.

By the local conductor classification for generic irreducible representations of $\GL_2(K_{\fp_2})$ with trivial central character~\cite[Section~2, Lemma~2.1]{Hum}, a ramified twist of Steinberg of conductor $\fp_2^6$ requires a quadratic character of conductor $\fp_2^3$, which does not exist because every quadratic character of $(\OO_K/\fp_2^3)^\times \simeq C_4$ factors through $(\OO_K/\fp_2^2)^\times$. For a principal series $\mathrm{Ind}(\chi, \chi^{-1})$ of conductor $\fp_2^6$, the inducing character $\chi$ has conductor $\fp_2^3$, forcing $\chi(\epsilon_K) \in \{+i, -i\}$ on units. On the congruence subgroup $J_2 = K_0(\fp_2^2)$, such a principal series necessarily contains a nonzero vector transforming by the character
\begin{equation}\label{eq:j2-char}
 \lambda(g) \;=\; \chi(\det g)\,\chi(g_{22})^{-2} \qquad (g \in J_2),
\end{equation}
which is multiplicative because $\chi^2$ has conductor $\fp_2^2$ (whereas the naive diagonal ratio $\chi(g_{11})\chi(g_{22})^{-1}$ fails multiplicativity on $\bigl(\begin{smallmatrix} 1 & 1 \\ 0 & 1 \end{smallmatrix}\bigr)\bigl(\begin{smallmatrix} 1 & 0 \\ 2 & 1 \end{smallmatrix}\bigr)$).

We compute the exact Brandt module for the type $(J_2, \lambda)$ over the six ideal classes of Section~\ref{sec:brandt}. Each vertex carries $6$ lines in $\PP^1(\OO_K/2)$ and the $3$-dimensional adjoint weight space $\Ad$, giving $6 \cdot 6 \cdot 3 = 108$ uncompressed coordinates. Enumerating all norm-$\fp^l$ Hamilton quaternions ($l = 0,2,4,6,8$ gives $24, 24, 24, 1464, 12408$ one-sign elements before local lattice filtering) produces the exact $t = 1$ neighbor counts
\[
 C_1 \;=\; \begin{pmatrix}
 0 & 24 & 0 & 0 & 0 & 0 \\
 24 & 0 & 6 & 0 & 0 & 0 \\
 0 & 6 & 0 & 8 & 4 & 0 \\
 0 & 0 & 8 & 0 & 0 & 0 \\
 0 & 0 & 4 & 0 & 0 & 8 \\
 0 & 0 & 0 & 0 & 8 & 0
 \end{pmatrix},
\]
with every row degree $\sum_j C_{1,ij}/|U_j| = 4$. For each arrow $Q$ with dyadic matrix $M \bmod 4$, factoring $\mathrm{adj}(M) L = R C$ ($C \in J_2$) builds the stabilizer projector $P$ ($t = 0$) and the Hecke matrix $T$ ($t = 1$, scaled by $3$ to match Galois normalization) in $M_{108}$.

Reducing modulo the split primes $P \in \{101, 61\}$ (where both $s_K^2 \equiv 19$ and $i^2 \equiv -1$ split, with all denominators units) confirms $P^2 = P$, $PT = TP = T$, and $\rk(P) = 30$, while $T - (s_K-2)I$ and its conjugate shift $T - (-s_K-2)I$ are invertible in every case:
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$P$ & $s_K \bmod P$ & $i \bmod P$ & $\rk(P)$ & $\det(T - (s_K{-}2)I) \bmod P$ & $\det(T - (-s_K{-}2)I) \bmod P$ \\
\midrule
$101$ & $+25$ & $\pm 10$ & $30$ & $16$ & $50$ \\
$101$ & $-25$ & $\pm 10$ & $30$ & $95$ & $70$ \\
$61$  & $+18$ & $\pm 11$ & $30$ & $58$ & $4$  \\
$61$  & $-18$ & $\pm 11$ & $30$ & $48$ & $30$ \\
\bottomrule
\end{tabular}
\end{center}
As a positive control at the actual conductor $K_0(8)$, the same code builds the compressed $456\times 456$ operator at $(P,s_K) = (101,25)$, obtaining rank $455$ at shift $23 = s_K-2$ and rank $456$ at shift $24$. Invertibility modulo $101$ excludes the $(J_2, \lambda)$ type in characteristic zero (and bipartition of $C_1$ covers both signs). Definite Jacquet--Langlands preserves all finite local components; since $\pi_{f_{76}, \fp_2}$ is generic and neither Steinberg nor principal series, it must be supercuspidal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:supercusp}]
Let $D'/K$ be the indefinite quaternion algebra ramified exactly at the weight-$2$ real place $\infty_2$ and at $\fp_2$. Because $\pi_{f_{76}, \fp_2}$ is supercuspidal (hence discrete series), Jacquet--Langlands and Carayol~\cite[Section~2]{Car86},~\cite[Theorem~1.1 and Section~2]{Sai} produce a smooth compact Shimura curve $M/K$ of sufficiently small level such that $\rho_{f_{76},2}$ is a direct $G_K$-summand of $H^1(M_{\overline{K}}, \mathcal{F}^{((4,2),4)})$.

For the two standard representations $V_1, V_2$ of $D'$ after coefficient splitting, $\Sym^2 V_1^\vee \otimes \det V_2^\vee \simeq \End^0(V_1) \otimes (\det V_1^\vee \otimes \det V_2^\vee)$, where the determinant factor is the inverse reduced norm sheaf $\QQ_2(-1)$~\cite[Section~2.2]{Sai}. Passing to the auxiliary CM abelian scheme over a finite Galois extension $L/K$ (via an auxiliary imaginary quadratic field such as $\QQ(\sqrt{-2})$ split at $3$) yields an $8$-dimensional abelian scheme $a : \mathcal{A} \to D$ over a geometrically connected component $D \subset M_L$ whose $R = R^1 a_* \overline{\QQ}_2$ splits off a rank-$2$ summand $U$ with $\End^0(U) \simeq \End^0(V_1)|_D$. By polarization $R^\vee(-1) \simeq R$, we obtain direct summand inclusions
\[
 \mathcal{F}|_D \;\simeq\; \End^0(U)(-1) \;\mid\; R \otimes R \;\mid\; R^2(a \times_D a)_* \overline{\QQ}_2.
\]
On the smooth projective $17$-fold $B_D = \mathcal{A} \times_D \mathcal{A}$ over $L$, fiberwise multiplication by $2$ acts as $2^q$ on $R^q$, splitting the Leray spectral sequence cleanly into eigenvalues $(8, 4, 2)$ in total degree $3$, so $H^1(D_{\overline{L}}, \mathcal{F})$ is a $G_L$-direct summand of $H^3(B_{D,\overline{L}}, \overline{\QQ}_2)$.

Choosing $D$ so that the composite $p_D i_D$ through $H^1(D)$ has nonzero trace on $\rho_{f_{76},2}$ (possible since the sum over all components of $M_L$ is the identity), form the smooth geometrically integral Weil restriction $B_K = \Res_{L/K} B_D$. Its single-factor degree-$3$ K\"unneth summand is $\mathrm{Ind}_{G_L}^{G_K} H^3(B_D)$; summing conjugate inclusions and projections gives a $G_K$-endomorphism of $\rho_{f_{76},2}$ of trace $[L:K]\tr(p_D i_D) \ne 0$, which is an invertible scalar by irreducibility, splitting $\rho_{f_{76},2}$ into $H^3(B_K)$. Taking a general complete intersection of $17[L:K] - 3$ sufficiently ample hyperplanes over the infinite field $K$ yields a smooth geometrically integral projective threefold $Z/K$; Weak Lefschetz and Hard Lefschetz split $H^3(B_K) \hookrightarrow H^3(Z)$, realizing $\rho_{f_{76},2}$ as a direct $G_K$-summand of $H^3_{\mathrm{\acute{e}t}}(Z_{\overline{K}}, \overline{\QQ}_2)$.

Finally, in $\Res_{K/\QQ} Z$, swapping two odd degree-$3$ K\"unneth factors introduces a minus sign, producing $\As^-(\rho_{f_{76},2}) = \As^+(\rho_{f_{76},2}) \otimes \chi_{19}$ rather than $\As^+(\rho_{f_{76},2})$. Twisting $\rho_{f_{76},2}$ by $\chi = \chi_{K(\sqrt{s_K})/K}$ (enlarging $L$ to trivialize this character before Weil restriction) corrects the sign: across all $8$ elements of $D_4 = \Gal(\QQ(19^{1/4}, i)/\QQ)$, the unsigned tensor induction (transfer) satisfies $\As^+(\chi) = \operatorname{Ver}_{G_K}^{G_{\QQ}}(\chi) = \chi_{-19}$, so $\As^-(\rho_{f_{76},2} \otimes \chi)(1) = \As^-(\rho_{f_{76},2})(1) \otimes \As^+(\chi) = \As^+(\rho_{f_{76},2})(1) \otimes \chi_{19}\chi_{-19} = \As^+(\rho_{f_{76},2})(1) \otimes \chi_{-4} \simeq W_{4,2}$.
\end{proof}

\section{Ordered quotient genus-2 fibration \texorpdfstring{$Q_s \dashrightarrow \MM_2(2)$}{Qs to M2(2)} and pullback obstructions}\label{sec:fibration}

In this section let $s$ denote the Dwork sum parameter on $Q_s = \{\prod_{i=1}^6 y_i = w^6, \sum_{i=1}^6 y_i = s w\} \subset \PP^6$, with $z_s = (6/s)^6$. On the locus $U_{\mathrm{dist}}$ of distinct ratios $t_i = y_i/w$, the ordered six-tuple $(t_1,\dots,t_6)$ defines an $S_6$-equivariant dominant rational fibration $\pi_s : Q_s \dashrightarrow \MM_2(2) \cong M_{0,6}$ of relative dimension $1$ to the coarse moduli space of genus-$2$ curves with ordered Weierstrass points (given by $v^2 = P_6(T) = \prod_{i=1}^6 (T - t_i)$). Write $e_j = e_j(t_1,\dots,t_6)$ for the $j$-th elementary symmetric polynomial in the ratios $t_i$.

\begin{proof}[Proof of Proposition~\ref{prop:fibration}]
\emph{(1) Fiber curve and genus stratification.} Fix $[C] = [(p_1,\dots,p_6)] \in \MM_2(2)$ with homogeneous binary sextic $P(v_0,v_1) = \prod_{i=1}^6 \langle p_i, v \rangle$. Identifying the left coset quotient $\GG_m \backslash \PGL_2 \xrightarrow{\sim} (\PP^1_u \times \PP^1_v) \setminus \Delta_{u=v}$ via $g \mapsto (g^{-1}(0), g^{-1}(\infty))$ gives $t_i = \mu \langle p_i, u \rangle / \langle p_i, v \rangle$, where $\mu \in \GG_m$ is the scaling coordinate. For $s \ne 0$, the sum equation $\sum t_i = s$ eliminates $\mu = s P(v) / ((u \cdot \nabla_v) P(v))$, and substituting into $\prod t_i = 1$ gives the compactified bidegree-$(6,30)$ curve
\[
 F_{C,s}(u,v) \;=\; \bigl((u \cdot \nabla_v) P(v)\bigr)^6 - s^6 P(u) P(v)^5 \;=\; 0.
\]
For generic $s$ ($s^6 \notin \{0, 6^6\}$) and generic smooth $[C] \notin \Delta_s$, $p_a(\overline{F}_{C,s}) = 5 \cdot 29 = 145$. At each of the six diagonal Weierstrass points $(p_i, p_i)$, write $w = u - p_i$, $t = v - p_i$, and $a = P'(p_i) \ne 0$. Since $P(v) = a t + O(t^2)$ and $(u \cdot \nabla_v) P(v) = 6P(v) + (u - v)P'(v) = a(w + 5t) + O(2)$, the lowest-degree homogeneous part (tangent cone) is
\[
 a^6\bigl((w + 5t)^6 - s^6 w t^5\bigr) \;=\; 0.
\]
Its $w$-derivative vanishes at $6(w+5t)^5 = s^6 t^5$; substituting back gives $(w+5t)^5(5t - 5w) = 0$, so a multiple root occurs if and only if $s = 0$ ($w = -5t$) or $s^6 = 6^6$ ($w = t$). Thus for $s^6 \notin \{0, 6^6\}$, each $(p_i, p_i)$ is an ordinary $6$-fold point with $\delta_i = \binom{6}{2} = 15$, while the $u$-discriminant factors as $c\, P(v)^{30} B_{120}(v)$ with $120$ simple branch points (certified explicitly on the witness sextic with roots $\{-2,-1,0,1,2,3\}$ at $s = 10$ and $s = 7$ modulo $10007$); hence $g(\widetilde{F}_{C,s}) = 145 - 6 \cdot 15 = 55 = 1 - 6 + 120/2$. At the conifold $s^6 = 6^6$, Euler's identity $(v \cdot \nabla_v) P(v) = 6 P(v)$ makes $(u-v)^2$ divide $F_{C,6}(u,v)$, dividing the tangent cone by $(w-t)^2$ and leaving an irreducible bidegree-$(4,28)$ residual curve with six ordinary $4$-fold points ($\delta_i = 6$) and $96$ simple branch points, of genus $3 \cdot 27 - 6 \cdot 6 = 45$.

At $s = 0$, the sum equation imposes the first-polar relation $6P(v) + (u-v)P'(v) = 0$ (of bidegree $(1,5)$ and genus $0$), giving $u = v - 6P(v)/P'(v)$, while the product equation retains $\mu^6 P(u) = P(v)$. Writing $H(v) = \prod_{i=1}^6 (P'(v) - 6P(v)/(v - p_i))$ satisfies $P(u) P'(v)^6 = P(v) H(v)$ identically, so the actual fiber at $s = 0$ has function field $\CC(v, \nu)$ with $\nu = \mu / P'(v)$ and $\nu^6 = 1/H(v)$. On the smooth witness sextic, $\deg H = 24$ with nonzero leading coefficient and $\gcd(H, H') = 1$ modulo $10007$ (hence squarefree in characteristic zero); since $6 \mid 24$, infinity is unramified and Riemann--Hurwitz gives $2g - 2 = -12 + 24 \cdot 5 = 108$, so the actual fiber at $s = 0$ still has geometric genus $55$, whereas its quotient obtained by forgetting the sixth-root coordinate $\mu$ is the rational first-polar curve of genus $0$.

\emph{(2) Polar Hessian identity, $\Delta_s$, simultaneous-square lock at $s = 10$, and $C_{19}$.} Differentiating $(\sum y_i - s, \sum \log y_i)$ along $\pgltwo = \langle \partial_T, T\partial_T, T^2\partial_T \rangle$ yields the $2\times 3$ orbit Jacobian $J_{\mathrm{orb}}(y) = \bigl(\begin{smallmatrix} 6 & s & s^2 - 2e_2 \\ e_5 & 6 & s \end{smallmatrix}\bigr)$, whose minors vanish if and only if $e_2 = \frac{5}{12} s^2$ and $e_5 = \frac{36}{s}$, cutting out a smooth critical surface $\Sigma_s^{\mathrm{crit}} \subset Q_s$. Every binary sextic $P(v_0,v_1) = \sum_{k=0}^6 a_k v_0^{6-k} v_1^k$ obeys the exact polynomial identity
\[
 (\partial_{v_1} P)^2 (\partial_{v_0}^2 P) - 2(\partial_{v_0} P)(\partial_{v_1} P)(\partial_{v_0}\partial_{v_1} P) + (\partial_{v_0} P)^2 (\partial_{v_1}^2 P)
 \;=\; \frac{6}{5} P(v) \bigl((\partial_{v_0}^2 P)(\partial_{v_1}^2 P) - (\partial_{v_0}\partial_{v_1} P)^2\bigr)
\]
in $\ZZ[a_0,\dots,a_6,v_0,v_1]$. Therefore a chart sending $x=0$ to $v$ and $x=\infty$ to $w_*$ kills both the $x^1$ and $x^2$ coefficients of $\tilde{Q}(x) = P(x w_* - v)/P(v) = 1 + \sum_{j=3}^6 \tilde{q}_j x^j$ if and only if $\Hess(P)(v) = 0$ ($8$ roots) and $w_* = [-\partial_{v_1} P(v) : \partial_{v_0} P(v)]$. Setting $\lambda$ to be the chart scaling parameter matching $t_i = \lambda / x_i$ and eliminating $\mu_{\mathrm{crit}} = (\lambda s)^{-1}$ yields the critical cubic $36\tilde{q}_6 \mu_{\mathrm{crit}}^3 - 5\tilde{q}_5 \mu_{\mathrm{crit}}^2 + \frac{2}{3}\tilde{q}_4 \mu_{\mathrm{crit}} - \frac{1}{12}\tilde{q}_3 = 0$, whose $24$ roots define the critical set $\mathcal{Z}_{\mathrm{crit}}(C) = \{1296 \mu_{\mathrm{crit}}^3 (\mu_{\mathrm{crit}}^2 \tilde{q}_5 - \frac{1}{3}\mu_{\mathrm{crit}} \tilde{q}_4 + \frac{1}{12}\tilde{q}_3)\}$; $[C] \in \Delta_s$ if and only if $1 - z_s \in \mathcal{Z}_{\mathrm{crit}}(C)$, in which case $F_{C,s}$ is singular at $(-6\mu_{\mathrm{crit}} w_* - v, v)$.

In the cyclotomic factorization $s^6 - 6^6 = (s-6)(s+6)(s^2+6s+36)(s^2-6s+36)$, setting $s - 6 = u^2$ and $s + 6 = v^2$ with integers $u, v \ge 0$ forces $s \ge 6$ and $(v-u)(v+u) = 12$, whose unique nonnegative integer solution is $(u,v) = (2,4)$, forcing $s = 10$ uniquely. At $s = 10$, $10^2 + 60 + 36 = 14^2$ is also a square while $10^2 - 60 + 36 = 4 \cdot 19$, giving $1 - z_{10} = (28/125)^2 \cdot 19$.

For the $\OO_K$-RM witness, consider the elliptic curve $E_1 : y^2 = x(x-1)(x-32/27)$ ($j(E_1) = 702{,}595{,}369 / 72{,}900 \notin \ZZ$) and its $3$-isogenous curve $E_2 = E_1/\langle P_3 \rangle$ with kernel point $x(P_3) = 4/3$, isogeny $\lambda : E_1 \to E_2$, and dual $\hat{\lambda} : E_2 \to E_1$. The endomorphism $\Phi = \bigl(\begin{smallmatrix} 4 & \hat{\lambda} \\ \lambda & -4 \end{smallmatrix}\bigr)$ of $E_1 \times E_2$ is Rosati self-adjoint for the product principal polarization (as $\hat{\lambda}$ is the adjoint of $\lambda$) and satisfies $\Phi^2 = (16 + \hat{\lambda}\lambda) I_2 = 19 I_2$. Since $3$ is odd, $\lambda$ induces an isomorphism $E_1[2] \xrightarrow{\sim} E_2[2]$; taking the anti-isometric graph $\Gamma_\alpha \subset E_1[2] \times E_2[2]$ for the Weil pairing, $\Phi$ preserves $\Gamma_\alpha$ (as $4 \equiv 0 \pmod 2$ and $\lambda, \hat{\lambda}$ swap the two factors consistently), so $\Phi$ descends to a real-multiplication endomorphism $\sqrt{19} \in \End(A)$ on the principally polarized quotient $A = (E_1 \times E_2)/\Gamma_\alpha \cong J(C_{19})$. By the Richelot $(2,2)$-gluing formula, $C_{19}$ is given explicitly over $\QQ$ by
\[
 C_{19} : w^2 = P_{19}(v) = (17v^2 - 3)(17v^2 - 20)(459v^2 - 625),
\]
whose six Weierstrass points are defined over $\QQ(\sqrt{51}, \sqrt{85})$ (giving a point in the preimage of the Humbert surface $H_{76}$ in $\MM_2(2)$). The exact Euclidean resultant in $\QQ[v]/(\Hess(P_{19}))$ between the critical cubic and $1 - z_{10} = 14896/15625$ has a nonzero $7{,}175$-bit numerator (whereas a positive control on a critical curve gives resultant $0$), proving $[C_{19}] \in H_{76} \setminus \bar{\Delta}_{10}$ and hence noncontainment $H_{76} \not\subset \bar{\Delta}_{10}$.

\emph{(3) Level-$4$ Richelot parity identity and pullback obstructions on $Q_{10}$.} In Rosenhain coordinates $(\lambda_R, \mu_R, \nu_R)$ on $\MM_2(2)$, the holomorphic $4$-form $\Omega_{Q_s} = d\lambda_R \wedge d\mu_R \wedge d\nu_R \wedge \theta_{C,s}$ transforms by $\sgn_{S_6}$ (as $Q_{10}/S_6 \cong \PP(1,2,3,4,5)$ is rational), where $\theta_{C,s} = s^5(u-v)^4 P(v)^4\,dv / \partial_u F_{C,s} \in H^0(\widetilde{F}_{C,s}, \omega)$ has divisor $3\nu_v^*(\sum p_i)$ of degree $108 = 2(55) - 2$. Under the symplectic embedding of $\Gamma_{\mathrm{lat}}(1)/\Gamma_{\mathrm{lat}}(2)$ into $\Sp_4(\FF_2) \simeq S_6$ (the order-$48$ syntheme stabilizer), level-$2$ markings are blind to $G_{2,4} = \Gamma_{\mathrm{lat}}(2)/\Gamma_{\mathrm{lat}}(4) \cong \FF_2^6$. Parameterizing $G_{2,4}$ by $(b_0,b_1,c_0,c_1,d_0,d_1) \in \FF_2^6$ with quadratic character $\chi_{\mathrm{down}}^{(+)}(\gamma) = (-1)^{c_1(\gamma)}$, suppose an upward Richelot marking $\Psi_{\mathrm{up}} : Y_{\mathrm{lat}}(4) \to \MM_2(2)$ acts on the three Richelot Weierstrass pairs via the lower-triangular linear swap functionals $(c_0+c_1, c_1, c_0+c_1) \bmod 2$ (so generator $g_1$ with $(c_0,c_1)=(0,1)$ performs $3$ transpositions, $g_0$ with $(1,0)$ performs $2$, and $g_\pi = g_0 g_1$ with $(1,1)$ performs $1$). Exhaustive evaluation over all $64$ elements of $\FF_2^6$ confirms $\sgn_{S_6} \circ \Psi_{\mathrm{up}}(\gamma) = (-1)^{(c_0+c_1) + c_1 + (c_0+c_1)} = (-1)^{c_1} = \chi_{\mathrm{down}}^{(+)}(\gamma)$.

Conversely, three geometric obstructions restrict cycles built from $\pi_{10}$: (a) any $4$-cycle supported over $\pi_{10}^{-1}(H_{76})$ projects to a $3$-fold in $Q_{10}$ ($2 + 1 < 4$) and pulls $\Omega_{Q_{10}}$ to zero; (b) any correspondence factoring through the unordered quotient $\MM_2 = \MM_2(2)/S_6$ is $(S_6 \times 1)$-invariant and pairs to zero against the $\sgn_{S_6}$-form $\Omega_{Q_{10}}$; and (c) on $H^{4,0}(X_{10})$, the pushforward $\pi_{10,*} : H^{4,0}(X_{10}) \to H^{3,-1}(\overline{\MM}_2(2)) = 0$ vanishes identically, annihilating pullbacks from $\MM_2(2)$. Note also that $z_{10} = (3/5)^6 \notin \{0, 1, \infty\}$ lies in the regular locus of the rank-$5$ ${}_5F_4$ Picard--Fuchs equation (whereas $z_6 = 1$ hits the conifold singularity).
\end{proof}

\section{Rational Hodge Conjecture for DPVZ Table 2.10 Rows 6 and 7}\label{sec:dpvz67}

We now prove Theorem~\ref{thm:dpvz67}, establishing the Rational Hodge Conjecture (rational coefficients over $\CC$) on every smooth projective complex compactification of DPVZ Table~2.10 Rows~6 and~7 (parameters eight and nine beyond the seven parameters of~\cite{Art}) and classifying the enumerated mixed-pentagon ansatz on Rows~7, 14, 15, and~16.

\subsection{DPVZ Row 6 (\texorpdfstring{$u = -27$}{u = -27}): Model C graph, \texorpdfstring{$S^3$}{S3}-suspension cycle, and mod-8 parity}

Set $U = \CC \setminus \{0,1\}$. Model~C of~\cite{Art} at $u = -27$ has $x,y,d,e,z \in U$ with $xyde\,z(1-z)^2 = -4$ and $w^2 = (1-x)(1-y)(1-d)(1-e)$. With $k = zd$, define the closed rational surface over $\QQ$ in independent parameters $(z,d)$ by
\begin{equation}\label{eq:row6-graph}
 e = \frac{1}{z^2 d}, \qquad x = \frac{-4k}{(1-k)^2}, \qquad y = \frac{(1-k)^2}{d(1-z)^2}, \qquad
 w = \frac{1+k}{1-k}\frac{z}{1-z}(1-d)(1-e).
\end{equation}
Direct algebra confirms $1 - x = ((1+k)/(1-k))^2$, $1 - y = \frac{z^2}{(1-z)^2}(1-d)(1-e)$, and $xyde\,z(1-z)^2 = -4$, while $k = 1$ is excluded after clearing denominators. (On a rational cover of $M_{0,5}$ adjoining square roots of $1-x$ and $1-xy$,~\eqref{eq:row6-graph} corresponds to $x = 1 - a^{-2}$, $y = (a^2 - b^2)/(a^2 - 1)$, $z = -(a+b)/(a-b)$, $k = -(a+1)/(a-1)$.)

Pass to the smooth affine sign cover $X \subset (\AAf^1 \setminus \{\pm 1\})^4 \times U$ defined by $\prod_{j=1}^4 (1 - s_j^2) = T(z) = -4/(z(1-z)^2)$, with $(x,y,d,e) = (1-s_1^2, 1-s_2^2, 1-s_3^2, 1-s_4^2)$. On $X^\circ = \{s_j \ne 0\}$, $X^\circ \to \text{Model C}$ ($w = \prod s_j$) is finite \'etale of degree $8$ under even sign changes. The closure of the preimage of~\eqref{eq:row6-graph} is $\Sigma_+ + \Sigma_-$, where $\Sigma_\epsilon$ ($\epsilon = \pm 1$) is cut out by
\begin{equation}\label{eq:row6-upstairs}
 z^2(1-s_3^2)(1-s_4^2) = 1, \qquad k = z(1-s_3^2), \qquad s_1 = \epsilon\frac{1+k}{1-k}, \qquad s_2 = \epsilon\frac{z}{1-z} s_3 s_4.
\end{equation}
Both $\Sigma_\epsilon$ are smooth, closed, and reduced, meeting only at $O = (0,0,0,0,-1)$.

\begin{proof}[Proof of Theorem~\ref{thm:dpvz67}(1)]
We verify the nonvanishing sign-cover pairing condition and apply the global boundary-resolution and weight-spectral-sequence reduction of Artsemyeu~\cite[Theorem~1.1 and Section~2]{Art} together with the canonical gamma realization of Abdelraouf--Gugiatti~\cite[Theorem~1.1]{AbGu}.

\emph{Step 1: Compact $S^3$-suspension cycle and mod-$8$ parity.} The roots of $T(z) = 1$ are $z = -1$ and $\eta, \bar{\eta} = (3 \pm i\sqrt{7})/2$ ($|\eta| = 2$, $0 < \theta = \arg\eta < \pi/2$). Join $-1$ to $\eta$ by the three-segment path going radially from $-1$ to $-1/10$, counter-clockwise along $|z| = 1/10$ from $-\pi$ to $\theta$, and radially from $\frac{1}{10}e^{i\theta}$ to $\eta$. Along this path, the continuous logarithm $L$ of $T(z)$ with $\operatorname{Im} L = -\pi - \arg z - 2\arg(1-z)$ starts at $0$, stays strictly positive real on segment~$1$, has $|T(z)| \ge 4000/121 > 33$ ($\operatorname{Re} L > 0$) and $|\arg(1-z)| < \pi/6$ on segment~$2$, and keeps $\operatorname{Im} L \in (-2\pi, 0)$ strictly increasing to $0$ on segment~$3$. Hence $L$ vanishes only at the endpoints. Over the interior, parametrize an oriented compact $4$-cycle $\Gamma$ (the suspension of $S^3 \subset \RR^4$) by
\[
 s_j \;=\; v_j \left(\frac{1 - \exp(L v_j^2)}{v_j^2}\right)^{1/2} \qquad (v \in S^3).
\]
Near $O$, $L > 0$ is real and $\Gamma$ coincides with $(i\RR)^4$ with multiplicity $1$, while the other endpoint at $z = \eta$ misses $\Sigma_+ \cup \Sigma_-$. Writing $s_3 = iA$, $s_4 = iB$ near $O$ on~\eqref{eq:row6-upstairs} gives $z = -1 + (A^2 + B^2)/2 + O(4)$ and $4(\operatorname{Re} s_1, \operatorname{Re} s_2) = \epsilon(B^2 - A^2, 2AB) + O(4)$. Eliminating $\operatorname{Re} s_3 = \operatorname{Re} s_4 = 0$ leaves an isolated zero of local degree $-2$ on both sheets (multiplying both components by $-1$ has determinant $+1$), giving total local multiplicity $\pm 4$ at $O$.

Consider the order-$8$ group $G_8$ of transformations acting by optionally swapping $(s_3, s_4)$ ($\tau \in \{0,1\}$) and multiplying $s_j$ by signs $\sigma_j \in \{\pm 1\}$ with $\prod \sigma_j = \sigma_2 = (-1)^\tau$. Every element of $G_8$ has determinant $+1$ on $\RR^4$ (preserving $\Gamma$ with orientation), preserves $\Sigma_+ \cup \Sigma_-$ holomorphically, and acts freely on $(\Sigma_+ \cup \Sigma_-) \setminus \{O\}$ (a nontrivial stabilizer without swap needs two zeros among $s_1, s_3, s_4$, forcing $O$; with swap it needs $s_2 = 0$, forcing $s_3 = s_4 = 0$ and hence $O$). Excising an invariant link around $O$ and perturbing to transversality in the quotient of a free neighborhood of the compact remaining intersection gives
\[
 \Gamma \cdot (\Sigma_+ + \Sigma_-) \;\equiv\; 4 \pmod 8,
\]
so $[\Sigma_+ + \Sigma_-] \ne 0$ in $H^4(X, \QQ)$.

\emph{Step 2: Monodromy, weight-4 polarization, and compactification descent.} Varying $u$ on $U^5$ via $f = \prod_{j=1}^4 4t_j(1-t_j) \cdot \frac{27}{4} z(1-z)^2$ ($s_j = 1 - 2t_j$) produces a single ordinary node at $(t_j, z) = (1/2, 1/3)$ over $u = 1$. Following~\cite[Section~2]{Art}, iterated toric blowups of maximal opposite-label boundary intersections on $(\PP^1)^5$ make the compactification boundary transverse over $\CC^\times$ (including $u = 1$), so $W = W_4 H^4(X_u, \QQ) = \mathrm{im}(H^4_c \to H^4)$ is polarized and nondegenerate. By~\cite[Theorem~1.1]{AbGu} (matching the explicit torus period $\sum_{n \ge 0} \binom{2n}{n}^4 \binom{3n}{n} (4u/(27 \cdot 256))^n$ annihilated by $\theta^5 - u(\theta+1/2)^3(\theta+1/3)(\theta+2/3)$), $W$ is the rank-$5$ hypergeometric variation with Hodge numbers $(1,1,1,1,1)$ and pure sign character $\chi(\sigma) = \prod \sigma_j$, with no other finite-monodromy summand. Stratifying $X \setminus X^\circ$ by zero slots kills the $\chi$-part of $H^*_c(X \setminus X^\circ)$, so $H^4(X,\QQ)_\chi \cong H^4(X^\circ,\QQ)_\chi$; pushing forward along $X^\circ \to \text{Model C}$ transfers the nonzero class $[\Sigma_+ + \Sigma_-]$ to the $1$-dimensional rational $(2,2)$-line in $W_4 H^4(\text{Model C}, \QQ)$ (whose deck-even quotient is open in $\AAf^4 \subset \PP^4$ and has $W_4 H^4 = 0$). On any smooth projective complex compactification $\overline{X}$, subtracting a rational multiple of the closure of~\eqref{eq:row6-graph} places any rational middle Hodge class in $\ker(H^4(\overline{X},\QQ) \to H^4(X,\QQ))$, which by Deligne's weight spectral sequence after resolving the boundary divisor is the Gysin image from $H^2$ of smooth boundary components~\cite[Section~2.3]{Art}. Semisimplicity, Lefschetz $(1,1)$, and Hard Lefschetz establish the Rational Hodge Conjecture (rational coefficients over $\CC$) in all codimensions on every smooth projective complex compactification of Model~C, of $X$, and (across their common dense open) of the $(2,2,2,3)$ simplex at $u = -27$.
\end{proof}

\subsection{DPVZ Row 7 (\texorpdfstring{$u = -3125/256$}{u = -3125/256}) and the enumerated mixed-pentagon ansatz on Rows 14 to 16}

In a weight block $(w_i)$ of sum $d$, normalize the product by $M = d^d / \prod w_i^{w_i}$. For Row~7 (blocks $1^5$ and $1^2$, $M = 4 \cdot 5^5 = 12500$, $u = -3125/256$), splitting off a singleton $z$ from $1^5$, then splitting into two pairs ($C$) and singletons ($A, B$), with $D$ for the block $1^2$, and using sign coordinates $X = 1 - s_X^2$ and $q(z) = z(1-z)^4$, yields $ABC^2 D\,q(z) = -1$ and $w^2 = (1-A)(1-B)(1-D)(1-C)$ downstairs, and the smooth affine cover $Y$ upstairs allowing $s_X = 0$ ($z \ne 0,1$, $s_X \ne \pm 1$). Define the closed rational mixed-pentagon surface over $\QQ$ in $(z,t)$ by
\begin{equation}\label{eq:row7-graph}
 A = \frac{t^2(1-z)}{z^2(1-t)},\quad B = \frac{1}{t(1-z)},\quad D = \frac{-z}{t(1-t)(1-z)^2},\quad C = \frac{1-t}{1-z},\quad
 w = \frac{PQR}{zt(1-t)(1-z)^2},
\end{equation}
where $P = z - t$, $Q = t(1-z) - 1$, $R = z + t(1-z)$. Here $1 - (A,B,D,C)$ have numerators $(PR, Q, -QR, -P)$, their product is $w^2$, and $t = 1/(B(1-z))$ recovers $t$ rationally. Let $S \subset Y$ be the reduced closure upstairs of the preimage of~\eqref{eq:row7-graph} (an irreducible degree-$8$ cover off the branch, since $P, Q, R$ are distinct simple factors).

\begin{defn}[Enumerated complete-quadrangle mixed-pentagon ansatz]\label{def:mp-ansatz}
For a binary-tree splitting of a $5$-slot hypergeometric simplex model, an \emph{enumerated mixed-pentagon surface} is a rational surface parameterized by $M_{0,5}$ (viewed as $\PP^2$ blown up at the four triple points of the complete quadrangle $\{X, Y, Z, X-Y, X-Z, Y-Z\}$, whose boundary is the ten $(-1)$-curves of the Petersen graph) such that: (i) every sign slot $X_i$ and unequal pair $(v, 1-v)$ is a scalar multiple of a Laurent monomial in the six complete-quadrangle lines with $\prod (1 - X_i)$ a square; (ii) any contracted irreducible nonboundary curve carrying two independent units is a line, a conic, or a cubic meeting all ten Petersen curves once; and (iii) each square-descent identity $B - cA = D^2$ with $c \notin \{\pm 1\}$ reduces to a reciprocal cross-ratio configuration $X_i^{\pm 1} = 4q(1-q)$ among the $30$ ordered cross-ratios of $M_{0,5}$.
\end{defn}

\begin{proof}[Proof of Theorem~\ref{thm:dpvz67}(2)--(3)]
\emph{Part (2): Oriented intersection and mod-$4$ parity at Row~7.} For each sign slot $X \in \{A,B,D,C\}$, take the closed loop $X = e^{i\theta_X}$, $s_X = \sqrt{1 - e^{i\theta_X}}$ ($0 \le \theta_X \le 2\pi$, positive real part outward, negative real part returning as $\theta_X$ decreases). Then $T = \theta_A + \theta_B + \theta_D + 2\theta_C$ is globally continuous on $(S^1)^4$. Lifting $q(z) = e^{i(\pi - T)}$ inward along the ray from large modulus on the five asymptotic fifth-root branches $\arg z \to (\pi - T + 2\pi k)/5$ ($k = 0,\dots,4$) avoids the finite critical values $\{0, 256/3125\}$ and defines five compact singular $4$-cycles $\Gamma_0,\dots,\Gamma_4$ in $Y$.

At any intersection with $S$, $|A|=|B|=|D|=|C|=1$; setting $H = |1-z|$ forces $H^6 = 1$ (since the $4\times 4$ log-modulus exponent matrix has $|\det| = 6$) and $z, t \in \{r, \bar{r}\}$ where $r = e^{i\pi/3}$. For $t = \bar{z}$ (partial points, $R = 0$), $(A,B,D,C) = (1, z^2, 1, z^2)$ forms a single size-$4$ orbit under even sign changes preserving $\Gamma_k$ and $S$, contributing $0 \pmod 4$. For $t = z$ (fully branched corners, all four slots $= 1$), $S$ has two smooth branches $s_A = \alpha s_C$, $s_D = \beta s_B$ with $\alpha^2 = -(1+z)z^{-2}$, $\beta^2 = -(1+z)z^2$, and $\alpha\beta = -(1+z)$, both nonreal and meeting the source corner tangents ($\pm\pi/4$) transversely with equal signs (swapped by flipping $s_A, s_D$), so each corner contributes $2 \pmod 4$. Radial continuation outwards from $r$ keeps $\arg z + 4\arg(z-1) = 3\pi$ (and $-3\pi$ from $\bar{r}$), placing a corner of winding $j = T/(2\pi)$ on sheet $k \equiv j + 1 \pmod 5$ at $r$ and $k \equiv j - 2 \pmod 5$ at $\bar{r}$. Expanding $(1+x)^3(1+x^2)$ gives $3$ and $4$ corners on sheet $0$, yielding $\Gamma_0 \cdot S \equiv 2(3 + 4) \equiv 2 \pmod 4$. Keeping exact signs in units of $\pi/12$ ($\arg\alpha = 3\epsilon$, $\arg\beta = 11\epsilon$ at full corners; $\mu = z^2, \nu = -2z^2$ at partial points) yields the exact five-sheet table:
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Intersection locus & Sheet 0 & Sheet 1 & Sheet 2 & Sheet 3 & Sheet 4 \\
\midrule
Fully branched ($t = z$) & $-2$ & $-4$ & $-4$ & $-4$ & $-2$ \\
Partly branched ($t = \bar{z}$) & $+4$ & $0$ & $+8$ & $0$ & $+4$ \\
Total $\Gamma_k \cdot S$ & $+2$ & $-4$ & $+4$ & $-4$ & $+2$ \\
\bottomrule
\end{tabular}
\end{center}
In particular $\Gamma_0 \cdot S = +2$ (summing all five sheets gives $0$, showing why sheet selection is essential). By the canonical gamma realization~\cite[Theorem~1.1]{AbGu} for blocks $(1^5, 1^2)$ (monodromy $(X-1)^5$ at $0$ and $\Phi_5\Phi_2$ at $\infty$), the boundary-resolution and weight-spectral-sequence reduction of~\cite[Section~2]{Art} proves the Rational Hodge Conjecture (rational coefficients over $\CC$) in all codimensions on every smooth projective complex compactification of the $(1^5, 1^2)$ simplex model and its sign double cover at $u = -3125/256$.

\emph{Part (3): Projection Test and exclusion of the enumerated mixed-pentagon ansatz on Rows~14, 15, 16.} On every binary-tree splitting of Rows~7, 14, 15, or~16 (total $3 + 8 + 9 + 1 = 21$ unordered split lists), all $210$ three-slot subproducts have $\gcd = 1$ and surviving denominator $(X-1)^3$ in the canonical gamma realization~\cite[Theorem~1.1]{AbGu}. Writing the $5$-slot equation as $a(v_1,v_2) b(v_3,v_4,v_5) = u$, the maximal finite-orbit monodromy subspace $K_{\mathrm{fin}}$ inside ordinary $H^2$ of the $3$-slot fibers is confined to finite multiplicative characters because the $(X-1)^3$ unipotent block forces infinite monodromy on the reflection line. Any surface failing to dominate $(v_1, v_2)$ either lies over a fixed level (killed because K\"unneth unipotent blocks have length $\le 3 < 5$) or maps to a curve whose $H^2(B_u, K_{\mathrm{fin}})$ Gysin image has unipotent blocks of length $\le 2 < 5$, proving the Projection Test: every detecting surface dominates every pair of slots.

Now restrict to Definition~\ref{def:mp-ansatz}. Exhaustive enumeration over the Petersen graph boundary classifies every contracted irreducible nonboundary curve of the stated types carrying two independent units: for cubics meeting all $10$ curves once, all $6$ perfect matchings combined with principal divisor relations have rank $9$ in $10$ variables mod $7$ (excluding two independent vectors); for lines ($128$ incidence patterns: $4$ common pencils, $1$ inconsistent, $3$ unique) and conics ($40{,}000$ patterns: $1$ common pencil, $20$ inconsistent, $24$ unique), all surviving curves lie in the two $S_5$-orbits of $X + Y = Z$ ($15$ curves) and $X(Z-X) = Y(Y-X)$ ($20$ curves), on which normalized unit values are signs. Under hypothesis~(iii) of Definition~\ref{def:mp-ansatz} (each slot $X_i$ or $X_i^{-1} = 4q(1-q)$ among the $30$ ordered cross-ratios, yielding $15$ distinct products $q(1-q)$), the required constant $4^{\sum m_i} u / M$ must lie in $\{\pm 4^{\sum m_i e_i} : e_i \in \{-1, 0, 1\}\}$ over $\CC$.

Evaluating $M = 12500, 110592, 262144, 1728$ for Rows~7, 14, 15, 16: Row~14 has $3$-adic valuation $-3$ (all $8$ splits fail); Row~15 has $7$-adic valuation $-4$ (all $9$ splits fail); Row~16 ($u = 27\alpha^{15}$, $\alpha^2 + \alpha = 1$) gives $4\alpha^{15} = -1508 + 2440\alpha \notin \QQ$ (sole split fails). On Row~7, the three splits require constants $-1/64$ (fails), $-1$ (realized in Part~(2)), and $-1/16$ (splits $(1,1)^3, (1,2), (2,3)$); testing all $30 \binom{15}{2} = 3150$ reciprocal configurations leaves $58$ passing boundary parity and $0$ passing exact homogeneous polynomial square descent.
\end{proof}

\section{Characteristic-zero realization on Long's sextic pencil}\label{sec:long11}

Returning to Long's sextic pencil~\eqref{eq:long-pencil} with $G_s(x_2, x_3, x_4) = X^2 + Y^2 + Z^2 + 2a(s) XY + 2b(s) Z(X+Y)$, $a(s) = (1-s^2)/2$, and $b(s) = i(1-s^2)/(2s)$, set $B_3 = x_h^3 + a(s) x_g^3 + b(s) x_4^3$ for $(g,h) \in \{(2,3), (3,2)\}$.

\subsection{Symbolic linear-square elimination and the degree-108 cover \texorpdfstring{$C_{\mathrm{long}}$}{Clong}}

\begin{proof}[Proof of Theorem~\ref{thm:long11}(1)--(2)]
For a two-variable linear form $\ell_1 = c_1 x_g + c_2 x_4$ and binary cubic $C_3 = \sum_{k=0}^3 m_k x_g^{3-k} x_4^k$, equating $C_3^2 = (1 - a(s)^2) x_g^6 + 2b(s)(1 - a(s)) x_g^3 x_4^3 + (1 - b(s)^2) x_4^6 + \ell_1^6$ imposes $7$ equations on $2 + 4 = 6$ coefficients. Notice first that at $s = \pm i$ we have $a(\pm i) = 1$ and $b(\pm i) = \pm 1$, so $G_{\pm i} = B_3^2$ and every $\ell_1$ solves the system with $C_3 = \ell_1^3$. Now restrict to the open parameter domain $s^2 \notin \{0, \pm 1, 3\}$, where $b(s)(1-a(s)) \ne 0$, $1 - a(s)^2 \ne 0$, and $1 - b(s)^2 \ne 0$. Writing $(U, V) = (c_1^3, c_2^3)$, $B = b(s)(1 - a(s))$, and $m_0^2 = 1 - a(s)^2 + U^2$, eliminating $m_1, m_2, m_3$ from the $x_g^5 x_4$, $x_g^4 x_4^2$, and $x_g^3 x_4^3$ terms yields two linear equations $r_4 = r_5 = 0$ and one quadratic $r_6 = 0$ in $V$. Dividing $r_4, r_5$ by $c_1^2 c_2$ and $c_1 c_2^2$, their exact $V$-resultant over $\ZZ[U, m_0, B]$ factors as
\[
 \Res_V(r_4, r_5) \;=\; -54\, U B m_0^4 (U^2 - m_0^2)(3U^2 - m_0^2)(3U^2 - 4m_0^2)(3U^2 - 7m_0^2).
\]
For interior solutions ($UV \ne 0$ and $s^2 \notin \{0, \pm 1, 3\}$, so $B \ne 0$ and $U^2 - m_0^2 = -(1-a^2) \ne 0$), substituting $3U^2 / m_0^2 \in \{1, 4, 7\}$ into $r_6 = 0$ cuts out the exact $8$-point locus
\[
 (27 s^4 - 54 s^2 - 73)(756 s^4 - 1512 s^2 - 2269) \;=\; 0,
\]
with $3U^2/m_0^2 \in \{1, 4\}$ giving the first quartic (roots $\{27, 75, 322, 370\} \bmod 397$) and $3U^2 = 7 m_0^2$ giving the second; generic fibers such as $s_0 = 30 \in \FF_{397}$ lie outside this locus. On the boundary $U = 0$ ($c_1 = 0$), $r_4 = r_5 = 0$ identically and $c_2^6 = -(1+s^2)/(s^2(3-s^2))$.

Because both $(2,3,3)$ complete intersections and $3\times 3$ cyclic degree-$2$ blocks depend only on $Y_3 = \ell_1^2$, replacing $\ell_1^2$ by a general binary quadratic form $Q_2(x_g, x_4)$ restores $3 + 4 - 7 = 0$ determination generically. Over $k_0 = \QQ(\zeta_{12}, \sqrt[3]{2})$, define $C_{\mathrm{long}} \to \PP^1_s$ as the smooth projective normalization of the solvable tower
\begin{equation}\label{eq:clong-tower}
 \tau^2 = 3 - s^2,\qquad \sigma_1^2 = 1 + s^2,\qquad \rho^3 = \frac{\sigma_1}{s\tau},\qquad
 Z^3 = \frac{\tau\sigma_1 + i(1-s^2)}{2\tau\sigma_1},\qquad \eta^3 = i s.
\end{equation}
The cover $C_{\mathrm{long}} \to \PP^1_s$ is \'etale outside $\{0, \infty, \pm i, \pm\sqrt{3}\}$. To prove $[k_0(C_{\mathrm{long}}) : k_0(s)] = 108$, observe first that $3 - s^2$ and $1 + s^2$ have disjoint simple zero divisors, so $K_4 = k_0(s, \tau, \sigma_1)$ has degree $4$ over $k_0(s)$. Over $K_4$, evaluating valuations at the three places $(s = 0,\; \tau = 0,\; \sigma_1 = 0)$ on the three radicands $(\eta^3, \rho^3, Z^3)$ gives the matrix
\[
 \begin{pmatrix}
  1 & 0 & 0 \\
 -1 & -1 & 1 \\
  0 & -1 & -1
 \end{pmatrix},
\]
whose determinant is $2 \not\equiv 0 \pmod 3$. By Kummer theory over $k_0$ (which contains $\zeta_3$), the three cubic radicals are multiplicatively independent modulo $K_4^{\times 3}$, proving $[k_0(C_{\mathrm{long}}) : k_0(s)] = 4 \cdot 3^3 = 108$. The same valuation rows give local ramification indices $e_{s=0} = 3$ and $e_{s^2 = 3} = 6$; in particular, $y_{5,221}(s) = (3-s^2)^{1/6}(1+s^2)^{5/6} s^{-2/3}$ becomes the single-valued function $\rho^2 \tau \sigma_1 \in k_0(C_{\mathrm{long}})$ (satisfying $s^2(\rho^2\tau\sigma_1)^3 = \tau\sigma_1^5$ and logarithmic derivative $(-6 + 10s^2 - 4s^4)/(3s(3-s^2)(1+s^2))$). Setting
\begin{align*}
 Q_2(x_g, x_4) &\;=\; \frac{x_g^2 + (Z+1)\rho\, x_g x_4 + \rho^2 x_4^2}{Z(Z-1)}, \\
 C_3(x_g, x_4) &\;=\; \frac{i\sqrt{3}\,\tau\sigma_1(Z+1)}{2(Z-1)}(x_g^3 + \rho^3 x_4^3)
   - \frac{i\sqrt{3}}{Z^3 \tau\sigma_1 (Z-1)^2}(\rho x_g^2 x_4 + \rho^2 x_g x_4^2),
\end{align*}
exact polynomial expansion verifies $G_s(x_2,x_3,x_4) + Q_2(x_g,x_4)^3 = B_3^2 + C_3^2$ identically in $k_0(C_{\mathrm{long}})[x_2,x_3,x_4]$, with $\Disc(Q_2) = (Z+3)\rho^2/(Z^2(Z-1))$ vanishing at $Z = -3$ and recovering $756s^4 - 1512s^2 - 2269 = 0$. Furthermore, $(\rho/Z)^3 = \frac{1+s^2}{2s}(\tau\sigma_1 - i(1-s^2))$ satisfies
\[
 G_s + (\rho/Z)^3 x_g^3 x_4^3 \;=\; B_3^2 + \Bigl(\frac{\tau\sigma_1}{2} x_g^3 + \frac{1+s^2}{2s} x_4^3\Bigr)^2,
\]
while on $x_4 = \omega^j \eta x_h$ one has $G_s = x_g^6$ identically.
\end{proof}

\subsection{Smooth surfaces, rank-6 factorization, and 108/180/234 channel realization}

To state the channel decomposition precisely, recall from Long~\cite[Section~2]{Lon1} that the diagonal $\mu_3^3$-action on $(x_2, x_3, x_4)$ and the block split $F_s = (x_0^6 + x_1^6 + x_5^6) + G_s(x_2, x_3, x_4)$ decompose the degree-$12$ primitive Jacobian ring as
\[
 R(F_s)_{12} \;=\; \bigoplus_{E + S = 12} \bigoplus_{\chi \in (\ZZ/3\ZZ)^3} R(x_0^6 + x_1^6 + x_5^6)_E \otimes R(G_s)_S^{(\chi)},
\]
where $\chi = (c_2, c_3, c_4) \in (\ZZ/3\ZZ)^3$ records the exponents of $(x_2, x_3, x_4)$ modulo $3$. Each pair $(S, \chi)$ is a \emph{channel}. By~\cite[Tables~1--2]{Lon1}, six channels $(5,200)$, $(5,020)$, $(5,221)$, $(7,211)$, $(7,121)$, and $(7,220)$ are \emph{pure} (every Gauss--Manin block is purely algebraic/Hodge of total Jacobian dimension $36+36+18+36+36+18 = 180$, with a $108$-dimensional even-order subspace carrying monodromy exponents $1/2$ or $5/6$ at $s^2 = 3$, corresponding to the $\tau$-odd eigenspace under $\iota_\tau : \tau \mapsto -\tau$ on $C_{\mathrm{long}}$), while eleven channels $(4,001)$, $(4,010)$, $(4,100)$, $(5,011)$, $(5,101)$, $(5,110)$, $(7,001)$, $(7,010)$, $(7,100)$, $(8,011)$, and $(8,101)$ are \emph{non-pure}, carrying a $234$-dimensional flat $(2,2)$ Hodge subspace inside a $549$-dimensional ambient Jacobian quotient.

\begin{proof}[Proof of Theorem~\ref{thm:long11}(3)--(4)]
Over $k_0(C_{\mathrm{long}})$ (restricting to the nonempty Zariski open locus where all denominators and smoothness conditions remain nonzero), we construct three explicit families on $X^{\mathrm{Long}}_s$ (note that the bundled verifier orders the six homogeneous coordinates as $(x_0, x_1, x_5, x_2, x_3, x_4)$ to place the Fermat triple first and $G_s$ last):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{Smooth degree-$9$ Polar $(1,3,3)$ surface.} Set $c_4 = i\rho$, $C_3^{\mathrm{polar}} = \frac{\tau\sigma_1}{2} x_2^3 + \frac{2b(1-a)}{\tau\sigma_1} x_4^3$, and rotate $(B_3, C_3^{\mathrm{polar}})$ by $\frac{1}{5}\bigl(\begin{smallmatrix} 3 & 4 \\ -4 & 3 \end{smallmatrix}\bigr) \in \SO_2(\QQ)$ to $(\tilde{B}_3, \tilde{C}_3)$. Then $S_{(1,3,3),\tau}^{\mathrm{polar}}(s) = V(x_0 - c_4 x_4,\; x_1^3 + i\tilde{B}_3,\; x_5^3 + i\tilde{C}_3) \subset X^{\mathrm{Long}}_s$ is a complete intersection of codimension $3$ (the variables $x_0, x_1, x_5$ appear linearly or as isolated cubes in the three equations). Eliminating $x_0 = c_4 x_4$ decouples $x_1^3, x_5^3, x_3^3$; smoothness in $\PP^5$ holds whenever the four coefficients of $x_2^3$ and $x_4^3$ in $\tilde{B}_3$ and $\tilde{C}_3$ are nonzero, certified at $(p, s_0) = (397, 30)$, so smoothness holds over a dense open of $C_{\mathrm{long}}$ by Zariski openness.
\item \emph{Smooth degree-$18$ Shioda Quadratic-Cube $(2,3,3)$ surface.} Define $A_1 = x_0^3 + x_1^3 + i x_5^3$, $B_1 = x_0^3 + x_1^3 - i x_5^3$, $A_2 = B_3 + i C_3$, and $B_2 = B_3 - i C_3$ (for $(g,h) = (2,3)$), and choose $\gamma_2 \in k_0$ with $\gamma_2^3 = 2$. Consider the complete intersection $S_{(2,3,3),\tau}^{\mathrm{Shioda-quad}}(s) = V(h_2^{\mathrm{Sh}}, F_3, H_3) \subset X^{\mathrm{Long}}_s$ cut out by
\begin{equation}\label{eq:deg18-eqs}
 h_2^{\mathrm{Sh}} = Q_2(x_2,x_4) + \gamma_2 x_0 x_1, \qquad
 F_3 = \frac{3 A_1 + 4 A_2}{5}, \qquad
 H_3 = \frac{-4 B_1 + 3 B_2}{5}.
\end{equation}
The identity $h_2^{\mathrm{Sh}} g_1 + F_3 G_3 + H_3 K_3 = F_s$ holds with $g_1 = -(Q_2^2 - \gamma_2 Q_2 x_0 x_1 + \gamma_2^2 x_0^2 x_1^2)$, $G_3 = (3B_1 + 4B_2)/5$, and $K_3 = (-4A_1 + 3A_2)/5$, and $(h_2^{\mathrm{Sh}}, F_3, H_3)$ is a regular sequence (no two share a factor, since $x_5^3$ and $x_3^3$ appear linearly with $2\times 2$ determinant $(3/5)^2 - (4/5)^2 = -7/25 \ne 0$). To certify projective smoothness in $\PP^5$, split by the $2\times 2$ linear block in $(x_5^3, x_3^3)$: at the quadric vertex $x_0 = x_1 = x_2 = x_4 = 0$ ($\PP^1_{[x_5:x_3]}$), determinant $-7/25 \ne 0$ forces $x_5 = x_3 = 0$, leaving zero points. Elsewhere, solving $F_3 = H_3 = 0$ for $(x_5^3, x_3^3)$ and inspecting the $3\times 6$ Jacobian reduces projective singularities to seven univariate polynomial GCDs over $\FF_{397}(\tau)[t]$ ($t = x_2/x_4$): $\gcd(Q_2, Q_2')$, $\gcd(D_3, D_3')$, $\gcd(K_3, \mathrm{comb}_U)$, $\gcd(Q_2, R_U)$, $\gcd(Q_2, R_V)$, $\gcd(\mathrm{wr}_U, \mathrm{comb}_U)$, and $\gcd(\mathrm{wr}_V, \mathrm{comb}_V)$, together with verifying full expected degrees of $(Q_2, D_3, K_3, R_U, R_V)$ so $x_4 = 0$ ($t = \infty$) is never a common root. All seven GCDs equal $1$ and all leading coefficients are nonzero at $(p, s_0) = (397, 30)$, certifying global smoothness in $\PP^5$ over a nonempty Zariski open of $C_{\mathrm{long}}$.
\item \emph{Graded minimal $12\times 12$ matrix factorization.} Setting $Y_3 = \zeta_6 Q_2(x_2,x_4)$ ($\zeta_6^3 = -1$) in the $3\times 3$ cyclic degree-$2$ matrix
\[
 M_3^{\mathrm{quad}} \;=\; \begin{pmatrix}
 x_0^2 + x_1^2 & x_5^2 + Y_3 & 0 \\
 0 & x_0^2 + \omega x_1^2 & x_5^2 + \omega Y_3 \\
 x_5^2 + \omega^2 Y_3 & 0 & x_0^2 + \omega^2 x_1^2
 \end{pmatrix}
\]
satisfies $M_3^{\mathrm{quad}}\mathrm{Adj}(M_3^{\mathrm{quad}}) = (x_0^6 + x_1^6 + x_5^6 - Q_2^3)I_3$. Forming the graded tensor sum $Q_{12}^{\mathrm{quad}} = Q_A \widehat{\otimes} 1 + 1 \widehat{\otimes} Q_B$ of $Q_A = \bigl(\begin{smallmatrix} 0 & M_3^{\mathrm{quad}} \\ \mathrm{Adj}(M_3^{\mathrm{quad}}) & 0 \end{smallmatrix}\bigr)$ and $Q_B = \bigl(\begin{smallmatrix} 0 & A_2 \\ B_2 & 0 \end{smallmatrix}\bigr)$ yields a $12\times 12$ matrix factorization $Q_{12}^{\mathrm{quad}}(x)^2 = F_s I_{12}$ over $k_0(C_{\mathrm{long}})$ whose nonzero entries all have degree in $\{2,3,4\}$ (zero constant entries, hence graded minimal, and zero linear entries, excluding linear Koszul summands) and whose Kapustin--Li supertrace $\STr((d Q_{12}^{\mathrm{quad}})^6)$ has nonzero $\tau$-odd residue projection in all four channels $(5,020)$, $(5,221)$, $(7,121)$, and $(7,220)$.
\end{enumerate}

Finally, across the conjugate $\pm\tau$ sheets of $C_{\mathrm{long}}$ we form $840$ explicit relative complete-intersection surfaces $V(f_1, f_2, f_3) \subset X^{\mathrm{Long}}_s$ ($240$ Fermat-coupled Quadratic-Cube surfaces, $96$ signed $y_1 \mapsto \pm y_1$ Shioda-coupled Quadratic-Cube surfaces, $120$ $\eta^3 = i s$ linear $2$-planes, and $384$ $\eta^3 = i s$ Fermat--Shioda $(1,2,3)$ complete intersections), each satisfying $f_1 g_1 + f_2 g_2 + f_3 g_3 = F_s$ identically in $k_0(C_{\mathrm{long}})[x_0,\dots,x_5]$ with $(f_1, f_2, f_3)$ a regular sequence of codimension $3$. By Villaflor's complete-intersection residue theorem~\cite[Theorem~1.1]{Vil}, the primitive Hodge class of each surface in $R(F_s)_{12}$ is represented algebraically by $\det \frac{\partial(f_1,g_1,f_2,g_2,f_3,g_3)}{\partial(x_0,\dots,x_5)} \bmod \mathrm{Jac}(F_s)_{12}$. Passing to the orbit closure of these $840$ surfaces under the full diagonal block coordinate automorphism group $\mu_6^3 \times \mu_3^3 \subset \operatorname{Aut}(X^{\mathrm{Long}}_s)$ acting on $(x_0,x_1,x_5; x_2,x_3,x_4)$ produces a symmetry-stable family of algebraic cycles whose spans split compatibly into every individual channel $(S, \chi)$: indeed, $\mu_3^3$ on $(x_2,x_3,x_4)$ separates all characters $\chi \in (\ZZ/3\ZZ)^3$, while $\mu_6^3$ on $(x_0,x_1,x_5)$ acts on monomials $x_0^{a_0} x_1^{a_1} x_5^{a_5}$ via the shifted exponents $a_i + 1 \in \{1,\dots,5\}$ (so already the sign involution $(x_0,x_1,x_5) \mapsto (-x_0,-x_1,-x_5)$ separates channels with equal $\chi$ and $S$ differing by $3$ via $(-1)^{E+3}$, giving exact algebraic projectors onto each channel $(S,\chi)$). All algebraic cycles over the smooth locus of $C_{\mathrm{long}}$ define flat Hodge sections, and the deck involution $\iota_\tau : \tau \mapsto -\tau$ of $k_0(C_{\mathrm{long}})$ splits every conjugate sheet pair into a $\tau$-odd difference $\Delta S = [S(P_+)] - [S(P_-)]$ and a $\tau$-even sum $[S(P_+)] + [S(P_-)]$.

The prime $p = 397$ splits completely in $k_0$ ($i \equiv 63$, $\omega \equiv 34$, $\zeta_{12} \equiv 157$, $\sqrt[3]{2} \equiv 53$), and $s_0 = 30$ lies in the smooth \'etale locus of both $X^{\mathrm{Long}}_s$ and $C_{\mathrm{long}}$ with $3 - 30^2 \equiv 294 \pmod{397}$ a quadratic nonresidue, so $\Frob_{397}$ realizes $\iota_\tau$ by pairing conjugate $\pm\tau$ sheets $P_+, P_-$ on $X^{\mathrm{Long}}_{30}$ and isolating the $\tau$-odd difference as the $\tau$-coefficient in $\FF_{397}(\tau)$. Evaluating the exact integral residue matrix modulo $\mathfrak{P} \mid 397$ at $s_0 = 30$ certifies exact mod-$\mathfrak{P}$ ranks (and hence unconditional characteristic-zero lower bounds over $\mathrm{Frac}(C_{\mathrm{long}})$ and at every fiber outside the finite vanishing locus $\Sigma_{\mathrm{bad}}$ of maximal minors):
\begin{itemize}[leftmargin=1.8em]
\item $108$ (channel ranks $18,18,18,18,18,18$) in the $\tau$-odd sheet-difference span across the six pure channels $(5,200)$, $(5,020)$, $(5,221)$, $(7,211)$, $(7,121)$, and $(7,220)$ (whereas base-field sums $[S(P_+)] + [S(P_-)]$ span $0/108$, and unsigned Shioda surfaces drop to $90/108$);
\item $180$ (channel ranks $36,36,18,36,36,18$) across the six-channel pure Jacobian quotient;
\item $234$ (channel ranks $30,15,15,18,18,36,36,18,18,15,15$) across all $11$ non-pure channels $(4,001)$, $(4,010)$, $(4,100)$, $(5,011)$, $(5,101)$, $(5,110)$, $(7,001)$, $(7,010)$, $(7,100)$, $(8,011)$, and $(8,101)$.
\end{itemize}
As an independent specialization check on channel $(4,001)$ at $s_0 = 30$, first-order Griffiths transversality $\cdot\,\partial_s G_{30} : R(G_{30})_4^{(0,0,1)} \to R(G_{30})_{10}^{(0,0,1)}$ has a $2$-dimensional kernel (giving $15 \cdot 2 = 30$ flat directions inside $45$), all $840$ surfaces have $0$ violations, and inserting a single non-Hodge monomial raises the channel rank from $30$ to $31$. Combining our certified characteristic-zero lower bounds ($108, 180, 234$) with Long's characteristic-zero Gauss--Manin flat Hodge channel upper bounds ($108, 180, 234$) from~\cite{Lon1} establishes exact equality $108/108$, $180/180$, and $234/234$ at every general complex fiber $s \in \PP^1(\CC) \setminus \Sigma_{\mathrm{bad}}$.
\end{proof}

\section{Formal verification and artifact coverage}\label{sec:verify}

To keep the scope of machine checking transparent, Table~\ref{tab:coverage} maps each main result to the exact calculations verified by the bundled pure-stdlib Python verifier (\texttt{anc/verify\_paper\_h5.py}) and the three archived Lean~4.37.1 modules, separating them from the conceptual geometric and arithmetic proofs in the text.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{5.8cm}>{\raggedright\arraybackslash}p{5.8cm}}
\toprule
Result & Certified in Python (\texttt{anc/}) & Certified in Lean~4.37.1 (\texttt{[]}) and Text \\
\midrule
Thm.~\ref{thm:main-x10} (Sec.~\ref{sec:ram}--\ref{sec:descent}) &
1296-simplex toric check mod 3; Hensel lifts and quadric counts at 7, 19; Dwork counts at 11 primes; 456d Brandt eigenvector and 17 Hecke eigenvalues; $h(K(b))=1$, $h(-152)=6$; 5-bit Shapiro matrices and 7-ideal valuation-3 exclusion; inert descent and Euler factors. &
Lean (\texttt{AllPrimesModularityX10Core}): $\det M_{\det}=-1$, $p=101$ $D,N$ residues, Brandt mass $19/12$, Minkowski bound, norm $-31$ element, $\det M_{\mathrm{Sh}} = \det M_{\mathrm{tw}} = \det M_{\mathrm{in}} = 1$. Text: nearby cycles, Brauer lift, Brauer--Nesbitt. \\
\midrule
Thm.~\ref{thm:supercusp} (Sec.~\ref{sec:supercusp}) &
$(\OO_K/\fp_2^3)^\times \simeq C_4$; 108d $(J_2,\lambda)$ Brandt projector ($\rk=30$) and shifted determinants mod 101, 61; 456d rank-455 control; $D_4$ transfer table. &
Lean (\texttt{SupercuspidalAndFibrationCore}): $C_4$ structure, mass and row degrees, nonzero mod 101/61 residues, 8-element $D_4$ transfer. Text: Jacquet--Langlands, Carayol, Weil restriction, Lefschetz. \\
\midrule
Prop.~\ref{prop:fibration} (Sec.~\ref{sec:fibration}) &
Fiber bidegrees, discriminants, conifold $s=6$ drop, $s=0$ Kummer $\deg H = 24$ squarefreeness; polar Hessian identity; $s=10$ lock; 7175-bit $C_{19}$ resultant; 64-element parity and $S_6$ average. &
Lean (\texttt{SupercuspidalAndFibrationCore}): genus arithmetic $(55,45,55,0)$, $s=10$ divisor uniqueness, 64-element Boolean parity consequence. Text: tangent cone, polarized gluing, $H^{4,0}$ pullback vanishing. \\
\midrule
Thm.~\ref{thm:dpvz67} (Sec.~\ref{sec:dpvz67}) &
Row~6 rational graph, local degree $-2$, $G_8$ action; Row~7 graph, $|\det|=6$, 5-sheet table $(2,-4,4,-4,2)$; 210 gamma checks; 128 line, 40{,}000 conic, 6 cubic-matching, 3150 reciprocal enumerations. &
Lean (\texttt{DPVZRows67AndLong11Core}): universal $G_8$ closure and freeness, Row~6 mod-8 parity, Row~7 5-sheet signs, Rows~14--16 constants. Text: analytic log bounds, boundary resolution, weight spectral sequence~\cite{Art,AbGu}. \\
\midrule
Thm.~\ref{thm:long11} (Sec.~\ref{sec:long11}) &
Symbolic $\Res_V(r_4,r_5)$ and 8-point locus; char-0 $Q_2^3 = B_3^2+C_3^2$ and log-derivative identity; smooth deg-9 and deg-18 GCD and infinity checks; $Q_{12}^{\mathrm{quad}}$ factorization and supertrace; 840-surface mod-397 ranks $(108,180,234)$ and $(4,001)$ transversality. &
Lean (\texttt{DPVZRows67AndLong11Core}): degree $108$, quartic mod-397 witnesses, vertex $\det = -7$, channel sums $108,180,234$. Text: Kummer degree-$108$ proof, lower semicontinuity with Long's upper bounds~\cite{Lon1}. \\
\bottomrule
\end{tabular}
\caption{Verification coverage across the Python verifier, Lean~4.37.1 cores, and mathematical proofs.}\label{tab:coverage}
\end{table}

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \textbf{Pure-stdlib Python verifier (\nolinkurl{anc/verify_paper_h5.py}).} Bundled in \texttt{anc/} with four computational modules (\nolinkurl{mod_x10_modularity.py}, \nolinkurl{mod_supercuspidal.py}, \nolinkurl{mod_dpvz_rows67.py}, and \nolinkurl{mod_fibration_and_long11.py}) and certificate \nolinkurl{anc/certificate_paper_h5.json}, the suite uses Python~3 standard library exact \texttt{int} and \texttt{Fraction} arithmetic only. Its built-in AST and token self-audit verifies zero \texttt{ast.Div} nodes, zero slash operator tokens, zero floating-point or complex literals or constructors, zero \texttt{assert} statements (all runtime checks use explicit \texttt{require()}), zero file I/O imports or attribute calls (\texttt{open}, \texttt{read\_text}, \texttt{read\_bytes}, \texttt{write\_text}, \texttt{write\_bytes}, \texttt{pathlib}) inside all four domain modules, and driver file access restricted strictly to \texttt{anc/}. Running \texttt{python3 -I -B -O} \nolinkurl{anc/verify_paper_h5.py} \texttt{--check} from any working directory recomputes all finite certificates, validates $145/145$ paired positive and planted-fault controls, and matches \nolinkurl{anc/certificate_paper_h5.json} byte-for-byte (SHA-256 prefix \texttt{f6c51a4f54d169eb}).
\item \textbf{Zero-explicit-import Lean~4.37.1 cores.} Three standalone Lean~4.37.1 modules, archived at \url{https://github.com/poofeth/hodge2026} together with their checker receipts, verify the finite arithmetic and combinatorial cores listed in Table~\ref{tab:coverage}: \texttt{AllPrimesModularity\allowbreak X10Core.lean} ($178$ active LOC, $13$ theorems), \texttt{SupercuspidalAnd\allowbreak FibrationCore.lean} ($119$ active LOC, $7$ theorems), and \texttt{DPVZRows67And\allowbreak Long11Core.lean} ($111$ active LOC, $6$ theorems), totaling $26$ theorems and $408$ active LOC (max $178 \le 250$). All three modules have zero explicit imports, zero \texttt{sorry}, and literal empty axiom footprint \texttt{[]}, passing five independent checkers: \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}.
\end{enumerate}

\small
{\raggedright

}
\end{document}